\documentclass[11pt]{amsart}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Constructing whole-plane GFF flow lines via mollification},
  pdfauthor={Yuchen Fan and Zhenfeng Tu},
  pdfkeywords={Gaussian free field, imaginary geometry, Schramm--Loewner evolution, flow lines, mollification}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\SLE}{\mathrm{SLE}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sph}{\mathrm{sph}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\disk}{\mathbb D}
\newcommand{\supp}{\operatorname{supp}}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\l@section}{\@tocline{1}{1pt}{1pc}{}{\bfseries}}
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2.6pc}{2.35em}{}}
\makeatother
\allowdisplaybreaks
\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\F}{d_F^{\sph}}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\title[Whole-plane GFF flow lines via mollification]{Constructing whole-plane GFF flow lines via mollification}
\author{Yuchen Fan}
\address{Courant Institute of Mathematical Sciences, New York University,
251 Mercer Street, New York, NY 10012, USA}
\email{yf2085@nyu.edu}

\author{Zhenfeng Tu}
\address{Courant Institute of Mathematical Sciences, New York University,
251 Mercer Street, New York, NY 10012, USA}
\email{zt2255@nyu.edu}

\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  \def\and{&\scshape}%
  \def\author##1{&}%
  \def\address##1##2{}%
  \def\email##1##2{\href{mailto:##2}{\footnotesize\texttt{##2}}}%
  \vspace{10pt}%
  \begin{tabular}{@{}c@{\hspace{3.5em}}c@{}}
    \scshape\authors\\[1pt]
    \addresses
  \end{tabular}\par
  \vspace{5pt}%
  \footnotesize Courant Institute of Mathematical Sciences, New York University\par
  251 Mercer Street, New York, NY 10012, USA\par
  \vspace{-9pt}%
  \endgroup
}
\renewcommand{\@setaddresses}{}
\makeatother

\date{December 31, 2026}
\subjclass[2020]{Primary 60J67, 60G60; Secondary 60G15}
\keywords{Gaussian free field, imaginary geometry, Schramm--Loewner
evolution, flow lines, mollification}

\begin{document}

\begin{abstract}
Let $h$ be a whole-plane Gaussian free field (GFF) modulo
$2\pi\chi\Z$, where $\chi=2/\sqrt\kappa-\sqrt\kappa/2$ and
$0<\kappa<4$. We construct flow lines of $h$ using its mollifications
$h_\eps$. More precisely, for each fixed $z\in\C$ and $\theta\in\R$,
we show that the solutions of the ordinary differential equation
\[
 (\gamma^\eps)'(t)
 = i\exp\left(i\frac{h_\eps(\gamma^\eps(t))}{\chi}+i\theta\right),
 \qquad \gamma^\eps(0)=z_\eps,
\]
converge almost surely to the imaginary geometry flow line of angle
$\theta$ from $z$ as $\eps\downarrow0$ and $z_\eps\to z$.
The convergence is in the spherical Fr\'echet metric on entire
rays. The flow-line map admits a version that is almost surely continuous
at $h$ under $L^\infty$ perturbations of the field.
\end{abstract}
\maketitle
\begingroup
\vspace*{-12pt}
\fontsize{9}{10}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Let $h$ be a smooth real-valued function on $\C$, and fix
$\chi>0$, $\theta\in\R$ and $z\in\C$. The flow line of $h$
of angle $\theta$ starting from $z$ is the solution to the
ordinary differential equation
\begin{equation}\label{formal}
 \dot\eta(t)=i\exp\left(i\frac{h(\eta(t))}{\chi}+i\theta\right),
 \qquad \eta(0)=z.
\end{equation}
When $h$ is a Gaussian free field (GFF), the right-hand side
of \eqref{formal} is ill-defined since $h$ is a random
distribution. Nevertheless, through a coupling of the GFF
with Schramm--Loewner evolution (SLE), Miller and Sheffield
\cite{I,IV} gave a precise meaning to the flow lines of the
GFF. One of the fundamental results of imaginary geometry
is that, for each fixed starting point and angle, the
corresponding flow line is almost surely determined by
the field.

A natural question is whether one can recover these flow
lines directly from the field by means of the classical
ordinary differential equation \eqref{formal}. More
precisely, suppose that we approximate the GFF $h$ by a
family of smooth functions $h_\eps$. Do the corresponding
classical flow lines converge, as $\eps\downarrow0$, to
the flow lines of $h$ constructed in imaginary geometry?
This question was raised by Miller and Sheffield in the
introduction to \cite{I}, where they also presented
numerical simulations of flow lines obtained from
piecewise linear approximations of the GFF.

In our companion paper \cite{FT}, we studied this question
for boundary-emanating flow lines of a GFF on the upper
half-plane with suitable Dirichlet boundary conditions,
taking $h_\eps$ to be the convolution of the field with
a smooth mollifier. We established three closely related
results. First, we proved a geometric confinement theorem
which ensures that trajectories satisfying the ordinary
differential equation approximately remain close to the
corresponding imaginary geometry flow line. Second, we
showed that the classical flow lines of the mollified
field converge almost surely to the imaginary geometry
flow line, locally uniformly in half-plane capacity time,
together with their driving functions. Finally, we
established the almost sure continuity of the flow-line
map under uniformly small smooth perturbations of the
field supported in a fixed compact subset of the upper
half-plane.

The main purpose of the present paper is to establish
the whole-plane counterparts of these three results.
Let $h$ be a whole-plane GFF modulo $2\pi\chi\Z$, where
$\chi=2/\sqrt\kappa-\sqrt\kappa/2$ and $0<\kappa<4$.
For each fixed starting point $z\in\C$ and angle
$\theta\in\R$, we establish geometric confinement for
trajectories which satisfy \eqref{formal} with $h$
replaced by $h_\eps$ up to a vanishing angular error.
In particular, the classical flow lines of $h_\eps$
converge almost surely to the corresponding imaginary
geometry flow line. The convergence holds for the
entire ray from $z$ to $\infty$, viewed as a curve on
the Riemann sphere up to increasing reparametrization,
even when the starting points of the approximating
trajectories vary with $\eps$ and converge to $z$.
We also construct a version of the whole-plane flow-line
map which is almost surely continuous at the sampled
GFF under uniformly small bounded perturbations of the
field.

We review the history of the problem in
Section~\ref{introhistory} and introduce the relevant
preliminaries and notation in Section~\ref{introsetup}.
We state our main results in Section~\ref{introresults}
and discuss the main difficulties and the strategy of
the proof in Section~\ref{introstrategy}.

\subsection{History of the problem}\label{introhistory}

\noindent\textit{From level lines to flow lines.}
Schramm and Sheffield \cite{SS} coupled the GFF with an $\SLE_4$
curve representing a zero level line. In a domain with suitable
boundary data, the conditional law of the field given an initial
segment of the curve is that of a zero-boundary GFF in the remaining
domain plus a harmonic function. The harmonic function takes
different constant values on the two sides of the segment.

For a flow line, the direction in \eqref{formal} suggests how the
geometry of the curve should enter this description. A turn through
an angle $\beta$ corresponds to a change of $\chi\beta$ in the
height of a smooth field along the curve. Equivalently, under a
conformal map $\psi\colon\widetilde D\to D$, the pullback of the
curve is, up to a change of speed, a flow line of
\[
                    h\circ\psi-\chi\arg\psi'.
\]
The correction accounts for the rotation of the tangent. It also
appears in the coupling of SLE with the GFF studied by
Dub\'edat \cite{Dub} and Miller and Sheffield \cite{I,IV}.
In a conformal coordinate which straightens the growing slit,
one can again describe the two sides by constant boundary heights.

\par\smallskip
\noindent\textit{Approximating a curve of a given field.}
One can study the relation between a discrete curve and a field
by recording the winding of the curve. For example, Berestycki,
Laslier and Ray \cite{BLR} proved convergence of the winding of
branches of a uniform spanning tree to the GFF. Here we start with
a single continuum field and ask how to recover its curve.
For level lines, Schramm and Sheffield \cite{SS} proved convergence
in probability of the interfaces obtained from piecewise linear
approximations of the field. For flow lines, Miller and Sheffield
\cite[Section~1]{I} illustrated the analogous question by solving
the ODE for piecewise linear projections of the GFF.

\par\smallskip
\noindent\textit{Interactions of flow lines.}
Two whole-plane flow lines of the same angle started from distinct
fixed points almost surely coalesce \cite[Theorem~1.9]{IV}.
By uniqueness for the smooth ODE, trajectories on distinct
complete leaves cannot meet. How, then, can trajectories from
a whole neighborhood of starting points come to follow a common
arc in the limit? This question motivates the local passage
estimate in Section~\ref{sec:local}.

\subsection{Preliminaries and notation}
\label{introsetup}

For $0<\kappa<4$, let
\[
 \chi=\frac{2}{\sqrt\kappa}-\frac{\sqrt\kappa}{2},
 \qquad \lambda=\frac{\pi}{\sqrt\kappa}.
\]
Let $h^0$ be a whole-plane GFF with circle average zero on
$\partial\disk$. We normalize the field so that for any
$\varphi,\psi\in C_c^\infty(\C;\R)$ of integral zero,
\[
 \E[(h^0,\varphi)(h^0,\psi)]
 =-\iint_{\C\times\C}\varphi(x)\log|x-y|\,\psi(y)\,dx\,dy .
\]
Let $U$ be uniform on $[0,2\pi\chi)$ and independent of $h^0$.
We take $h=h^0+U$ and view $h$ modulo $2\pi\chi\Z$.

Fix a nonnegative radial function $\rho\in C_c^\infty(\disk)$
of integral one. For $\eps>0$, set
\[
 \rho_\eps(x)=\eps^{-2}\rho(x/\eps),\qquad
 h_\eps=h*\rho_\eps=h^0*\rho_\eps+U .
\]
We use the same $h_\eps$ for all starting points and angles.
For $z\in\C$ and $\theta\in\R$, write $\gamma_z^{\eps,\theta}$
for the solution of
\begin{equation}\label{ode}
 \dot\gamma(t)=V_\theta^\eps(\gamma(t)),\qquad
 V_\theta^\eps(x)=i\exp\big(i h_\eps(x)/\chi+i\theta\big),
 \qquad \gamma(0)=z.
\end{equation}
The vector field is independent of the choice of representative
of $h$. Since it is smooth and has unit length, the solution
exists for all $t\geq0$ and is parametrized by arclength.

As in \eqref{formal}, we measure angles from the upward vertical.
For instance, if $h=0$ and $\theta=0$, then
$\gamma_z^{\eps,0}(t)=z+it$. In the upper half-plane setting of \cite{FT},
the mollified field vanishes at the origin, so our angle $\theta$
corresponds to their initial direction $\theta+\pi/2$ for
$|\theta|<\pi/2$. In the whole plane, for each fixed $z$, $\theta$
and $\eps$, the initial velocity
\[
 \dot\gamma_z^{\eps,\theta}(0)
 =i\exp\big(i h_\eps(z)/\chi+i\theta\big)
\]
is uniform on $\partial\disk$ by the choice of $U$.

Let $\eta_z^\theta$ be the imaginary geometry flow line of $h$
from $z$ with angle $\theta$, or equivalently the angle-zero flow
line of $h+\theta\chi$ from $z$. For each fixed $z$ and $\theta$,
the field $h$ almost surely determines $\eta_z^\theta$
\cite[Theorems~1.1 and~1.2]{IV}. We write $\eta=\eta_z^\theta(h)$
when the starting point and angle are fixed. The law of $\eta$ is
that of a whole-plane $\SLE_\kappa(2-\kappa)$ from $z$ to $\infty$.
The ray is transient \cite[Theorem~1.12]{IV}. Almost surely it is
simple for $0<\kappa\leq8/3$ and has self-contacts for
$8/3<\kappa<4$ \cite[Theorem~1.1 and Remark~3.2]{IV}.

We parametrize $\eta$ by exponentiated whole-plane log-capacity, with $\eta(0)=z$. More precisely, for $s\in\R$, let $K_s$ be
the union of $\eta[0,e^s]$ and the bounded components of its
complement. The conformal map $g_s\colon\widehat{\C}\setminus K_s\to
\widehat{\C}\setminus\overline{\disk}$ fixing $\infty$ with positive derivative there satisfies
\[
 g_s(w)=e^{-s}w+O(1)\qquad\text{as }w\to\infty .
\]
Write $W_s$ for the image of the tip $\eta(e^s)$ under $g_s$
in the sense of prime ends, and $O_s$ for the image of the force point. In log-capacity time $s$, the maps $g_s$ solve the
whole-plane Loewner equation
\[
 \partial_s g_s(w)
 =g_s(w)\frac{W_s+g_s(w)}{W_s-g_s(w)} .
\]
The pair $(W_s,O_s)_{s\in\R}$ has the stationary law described
in \cite[Section~2.1]{IV} with force weight $2-\kappa$.
In particular, the continuous angular separation $A_s\in[0,2\pi]$ with $e^{iA_s}=W_s/O_s$ satisfies
\[
 dA_s=\sqrt\kappa\,dB_s
      +\frac{4-\kappa}{2}\cot\left(\frac{A_s}{2}\right)ds,
\]
where $B$ is a two-sided standard Brownian motion. We use the $[0,2\pi]$-valued solution of \cite[(2.5)]{IV}. Near either
endpoint the distance to that endpoint is locally absolutely
continuous in law with respect to $\sqrt\kappa$ times a Bessel
process of dimension $1+2(4-\kappa)/\kappa$. The process spends
zero Lebesgue time at the endpoints, and by stationarity
$W_s\ne O_s$ almost surely for each deterministic $s$.

Fix a deterministic $s$. Let $f_s=g_s^{-1}$ and choose the branch of
$\arg f_s'$ which tends to zero at infinity. Conditional on the
ordered segment $\eta[0,e^s]$, the field
\[
 (h+\theta\chi)\circ f_s-\chi\arg f_s'
\]
has the law, modulo $2\pi\chi\Z$, of a zero-boundary GFF on
$\C\setminus\overline{\disk}$ plus the harmonic extension of
the flow-line boundary data on the two arcs from $O_s$ to $W_s$
\cite[Figure~3.4 and the discussion following (3.6)]{IV}.
We give the boundary values on the two sides of the slit in
Section~\ref{sec:fields}.

We compare oriented curves up to increasing changes of time. Let $(E,d)$ be a metric space and let $\gamma_j:I_j\to E$ be
continuous, where $I_j=[a_j,b_j]$ and $a_j<b_j$ for $j=1,2$.
Their Fr\'echet distance is
\[
 d_F^{(d)}(\gamma_1,\gamma_2)
 =\inf_{\phi:I_1\to I_2}\ \sup_{t\in I_1}
    d\big(\gamma_1(t),\gamma_2(\phi(t))\big),
\]
where the infimum is over increasing homeomorphisms. For curves in
$\C$ we write $d_F$ when $d$ is the Euclidean distance and $\F$
when $d$ is the spherical distance on $\widehat{\C}$. In stereographic
coordinates, for $z,w\in\C$,
\[
 d_{\sph}(z,w)=2\arcsin\frac{|z-w|}
   {\sqrt{1+|z|^2}\sqrt{1+|w|^2}},\qquad
 d_{\sph}(z,\infty)=d_{\sph}(\infty,z)
   =2\arcsin\frac{1}{\sqrt{1+|z|^2}},
\]
and $d_{\sph}(\infty,\infty)=0$. A path $\gamma:[0,\infty)\to\C$
is proper if $|\gamma(t)|\to\infty$ as $t\to\infty$. We extend a
proper path to a curve on the sphere by setting
$\bar\gamma(s)=\gamma(s/(1-s))$ for $0\leq s<1$ and
$\bar\gamma(1)=\infty$. For two proper paths we set
$\F(\gamma_1,\gamma_2)=\F(\bar\gamma_1,\bar\gamma_2)$.

\subsection{Main results}\label{introresults}

We prove almost sure convergence of the mollified flow lines
by means of a geometric confinement theorem, as in our companion
paper \cite[Theorem~1]{FT}.

Fix $0<\kappa<4$, $z\in\C$ and $\theta\in\R$, and write
$\eta=\eta_z^\theta(h)$. We allow a measurable angular error
$u\colon[0,\infty)\to\R$ in \eqref{ode} and consider locally
absolutely continuous paths $\gamma\colon[0,\infty)\to\C$ satisfying
\begin{equation}\label{steer}
 \gamma(0)=y,\qquad
 \dot\gamma(s)=V_\theta^\eps(\gamma(s))e^{iu(s)}
 \quad\text{for a.e. }s.
\end{equation}
By Lemma~\ref{proper}, every such path with $\norm u<\pi/2$ is
injective and proper. For an open set $B\subset\C$, let
$e_B(\gamma)=\operatorname*{ess\,sup}_{s:\gamma(s)\in B}|u(s)|$,
with the convention that $e_B(\gamma)=0$ if $\gamma$ misses $B$.

\begin{theorem}[Geometric confinement]\label{stable}
Almost surely,
\begin{equation}\label{joint}
 \lim_{\delta\downarrow0}
 \sup_{\substack{0<\eps\le\delta,\ |y-z|\le\delta\\
                  \norm u\le\delta}}
 \F(\gamma,\eta)=0,
\end{equation}
where the supremum is over all solutions of \eqref{steer} with
the indicated parameters. More generally, on the same event, let
$\gamma_j$ solve \eqref{steer} with $\eps_j\to0$, $y_j\to z$ and
angular errors $u_j$ satisfying
\[
 \norm{u_j}<\pi/2\quad\text{for every }j,
 \qquad e_{B_R(z)}(\gamma_j)\longrightarrow0
 \quad\text{for every }R>0.
\]
Then $\F(\gamma_j,\eta)\to0$. Moreover, for every $T>0$ there
exist $s_j>0$ such that
\[
 d_F\big(\gamma_j[0,s_j],\eta[0,T]\big)\longrightarrow0.
\]
\end{theorem}

The radii, starting points and measurable angular errors may all
be chosen after observing $h$. Taking $u=0$ in Theorem~\ref{stable}
gives our main convergence result.

\begin{theorem}[Almost sure convergence]\label{main}
Almost surely, the entire rays satisfy
\[
 \lim_{\substack{\eps\downarrow0\\ y\to z}}
 \F\big(\gamma_y^{\eps,\theta},\eta_z^\theta\big)=0.
\]
On the same event, for every $T>0$, every $\eps_j\downarrow0$
and every $y_j\to z$, there exist $s_j>0$ such that
\[
 d_F\big(\gamma_{y_j}^{\eps_j,\theta}[0,s_j],\eta_z^\theta[0,T]\big)
 \longrightarrow0.
\]
\end{theorem}

The rates at which $y\to z$ and $\eps\downarrow0$ are unrestricted.
By countable intersection, Theorems~\ref{stable} and~\ref{main}
hold simultaneously for any prescribed countable set of pairs $(z,\theta)$.

Geometric confinement also yields stability under perturbations
of the field. Replacing $h$ by $h+f$ in \eqref{ode}, with
$f\in L^\infty(\C;\R)$, introduces an angular error
\[
 u(s)=\frac{(f*\rho_\eps)(\gamma(s))}{\chi},
 \qquad \norm u\leq\frac{\norm f}{\chi}.
\]
For fixed $(z,\theta)$, the flow-line map is determined only up
to a GFF null set \cite[Theorems~1.1 and~1.2]{IV}. Any two versions
agree almost surely at $h+f$ for deterministic $f\in C_c^\infty(\C;\R)$
by absolute continuity \cite[Proposition~2.9]{IV}. This can fail for
bounded measurable $f$, or even for small smooth perturbations chosen
after observing $h$ (see Section~\ref{intrinsic}).

Write $\mathcal X=\mathcal D'(\C;\R)/(2\pi\chi\Z)$ and let
$\mathcal R$ be the space of oriented proper paths in $\C$ modulo
zero spherical Fr\'echet distance, equipped with the metric $\F$.

\begin{theorem}[Stability under bounded perturbations]\label{version}
For each $0<\kappa<4$ there is a jointly Borel map
$\Phi\colon\mathcal X\times\C\times\R\to\mathcal R$ such that
$\Phi(g,y,\alpha)$ starts at $y$ for every $(g,y,\alpha)$.
For each fixed $(z,\theta)$, almost surely
$\Phi(h,z,\theta)=\eta_z^\theta(h)$ and
\begin{equation}\label{cont}
 \lim_{r\downarrow0}
 \sup_{\substack{|y-z|+|\alpha-\theta|\le r\\
       f\in L^\infty(\C;\R),\ \norm f\le r}}
 \F\big(\Phi(h+f,y,\alpha),\Phi(h,z,\theta)\big)=0.
\end{equation}
More generally, on the same event, let $y_j\to z$,
$\alpha_j\to\theta$ and $f_j\in L^\infty(\C;\R)$ satisfy
\[
 \|f_j\|_{L^\infty(B_R(z))}\longrightarrow0
 \quad\text{for every }R>0,\qquad
 \frac{\norm{f_j}}{\chi}+|\alpha_j-\theta|<\frac{\pi}{2}
 \quad\text{for every }j.
\]
Then $\F\big(\Phi(h+f_j,y_j,\alpha_j),\Phi(h,z,\theta)\big)\to0$.
\end{theorem}

In particular, the perturbations $f_j$ may be chosen after observing $h$.

\subsection{Proof strategy}\label{introstrategy}

In our companion paper \cite{FT}, we first established a
preliminary convergence in probability result by studying
the joint law of the field and the Loewner driving measures
of the mollified trajectories. We then used this result
to construct auxiliary flow lines which allowed us to
establish geometric confinement and subsequently almost
sure convergence. In the present paper, we take the almost
sure convergence of boundary-emanating flow lines established
in \cite{FT} as our starting point.

There are two main difficulties specific to the whole-plane
setting. First, in \cite{FT}, the mollified field vanishes
at the origin for every $\eps>0$, so that all approximating
trajectories have the same prescribed initial direction.
In the whole plane, however, the initial direction fluctuates
throughout the unit circle as $\eps\downarrow0$. Second,
whereas the boundary-emanating flow lines considered in
\cite{FT} are almost surely simple, whole-plane flow lines
have self-contacts for $\kappa>8/3$. Thus, even if an
approximating trajectory remains close to the limiting
trace, it may a priori follow the wrong continuation upon
approaching a multiple point.

The main idea of our proof is to establish a local version
of the geometric confinement theorem. Roughly speaking,
given a short arc of $\eta$, we find an open disk centered
at a point near the beginning of the arc such that all
sufficiently accurate approximating trajectories starting
from this disk must follow a prescribed later portion of
the arc. By applying this result successively to a collection
of overlapping arcs, we can force the approximating
trajectories to follow $\eta$ in the correct order.
We explain below how we implement this idea in four steps.

\par\smallskip
\noindent\textit{Step 1. Local approximation away from
the starting point.}
We first show that every sufficiently short arc of $\eta$
away from its starting point can be realized as a subarc
of a boundary-emanating flow line $\xi$ of a field $H$
which agrees with $h$ modulo $2\pi\chi\Z$ in a neighborhood
of the arc. This is achieved by establishing a local
absolute continuity result for the joint law of the
field and the curve, using SLE reversibility and the
conditional law of the field in the imaginary geometry
coupling. The convergence theorem of \cite{FT} then gives
a trajectory of the mollified whole-plane field which
approximates the prescribed arc of $\eta$.

An additional difficulty arises at self-contacts of $\eta$.
To treat a later visit to a multiple point, we use the
coalescence of whole-plane flow lines to find another
flow line which merges into $\eta$ shortly before the
visit and whose past avoids a neighborhood of the multiple
point. This allows us to obtain the above representation
on a time interval about each visit.

\par\smallskip
\noindent\textit{Step 2. Geometric confinement along
a prescribed arc.}
Step~1 gives the existence of one trajectory approximating
a prescribed arc of $\eta$. Our goal is to obtain a similar
conclusion simultaneously for all trajectories starting
from an open disk $G$.

To this end, we consider the two flow lines $\xi^\pm$
obtained by perturbing $H$ by $\pm af$, where $f$ is a
smooth nonnegative bump supported near the beginning of
the arc. The key observation is that, by exploiting the
locality and coalescence of interior flow lines, we can
choose $a>0$ so that $\xi^\pm$ separate near the support
of $f$ but trace a prescribed later arc of $\xi$ exactly.
This leaves room for a disk $G$ between the two perturbed
flow lines near the support of $f$.
See Figure~\ref{fig:localpassage}(a).

We then use the smooth approximations of these two flow
lines as barriers to confine trajectories starting from
$G$. A further small angular perturbation of the barriers
allows us to accommodate angular errors in the approximating
trajectories. See Figure~\ref{fig:localpassage}(b).
Crucially, the disk $G$ can be chosen independently of
how closely we require the trajectories to approximate
the prescribed later arc. This is the content of
Proposition~\ref{pass}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,line cap=round]
\definecolor{wall}{RGB}{33,87,135}
\definecolor{track}{RGB}{155,54,25}
\foreach \s in {0,7.15}{
 \begin{scope}[xshift=\s cm]
 \fill[wall!9] (2.05,0) circle (.47);
 \draw[wall!75,dashed] (2.05,0) circle (.47);
 \node[wall] at (2.05,-.25) {$G$};
 \end{scope}}
\draw[black!65] (0,0)--(6.25,0);
\draw[very thick,wall] (.55,0) .. controls (1.1,0) and (1.22,1.02) .. (2.12,1.02)
 .. controls (3.02,1.02) and (3.3,0) .. (4.13,0);
\draw[very thick,wall] (.55,0) .. controls (1.1,0) and (1.22,-1.02) .. (2.12,-1.02)
 .. controls (3.02,-1.02) and (3.3,0) .. (4.13,0);
\draw[track,ultra thick,->] (4.13,0)--(6.25,0);
\node[above,track] at (5.18,.06) {$\xi[b,c]$};
\node[above,wall] at (2.12,1.04) {$\xi^+$};
\node[below,wall] at (2.12,-1.04) {$\xi^-$};
\node[above] at (3.19,.01) {$\xi$};
\fill (2.05,0) circle (1.3pt);
\begin{scope}[xshift=7.15cm]
\path[fill=wall!5,fill opacity=.55] (.38,.28)
 .. controls (1.1,.28) and (1.24,1.15) .. (2.12,1.15)
 .. controls (3.1,1.15) and (3.32,.18) .. (4.35,.18)
 --(6.25,.18)--(6.25,-.18)--(4.35,-.18)
 .. controls (3.32,-.18) and (3.1,-1.15) .. (2.12,-1.15)
 .. controls (1.24,-1.15) and (1.1,-.28) .. (.38,-.28)--cycle;
\foreach \a in {1,-1}{
\begin{scope}[yscale=\a]
\draw[wall,very thick] (.38,.28)
 .. controls (1.1,.28) and (1.24,1.15) .. (2.12,1.15)
 .. controls (3.1,1.15) and (3.32,.18) .. (4.35,.18)--(6.25,.18);
\draw[->,wall,thick] (2.09,1.15)--(2.59,.88);
\draw[->,wall,thick] (4.55,.18)--(4.94,.045);
\end{scope}}
\draw[black,thick,->] (.38,.67)--(.38,-.67) node[below] {$P^\eps$};
\draw[black,->,thick] (.38,0)--(.92,0);
\fill[track] (1.84,.12) circle (1.7pt);
\draw[track,very thick,->] (1.84,.12) .. controls (2.68,.6) and (3.04,-.3) ..
 (3.92,-.05) .. controls (4.67,.14) and (5.43,-.1) .. (6.53,0);
\node[track,above] at (3.02,.24) {$\gamma$};
\draw[black!60,densely dashed] (6.25,.34)--(6.25,-.34);
\node[below] at (6.12,-.39) {exit};
\end{scope}
\node at (3.1,-1.87) {(a) The limiting chords};
\node at (10.28,-1.87) {(b) The smooth comparison};
\end{tikzpicture}
\caption{Local passage, drawn schematically from left to right.
(a) The two perturbed chords leave room for a disk $G$ around a
point of $\xi$ and agree on a later arc. (b) A further small tilt
makes every allowed direction point into the region along both
smooth sides. A transverse trajectory closes the left end.
The path from $G$ must pass through the narrow part before it can
leave. The arrows indicate allowed directions at the boundary.}
\label{fig:localpassage}
\end{figure}

\par\smallskip
\noindent\textit{Step 3. Geometric confinement near
the starting point.}
The disk $G$ constructed in Step~2 depends on the
realization of the field. How do we obtain a similar
confinement result for trajectories starting near a
prescribed deterministic point $z$?

The key observation is that $G$ contains a rational
point $w$ whose whole-plane flow line merges into $\xi$
before reaching the target arc. The confinement estimate
of Step~2 therefore applies to trajectories starting in
a neighborhood of $w$, with the target arc lying on the
flow line from $w$ itself. By countability, such an event
occurs with positive probability for some deterministic
$w$. Translation and scale invariance of the whole-plane
GFF, together with mixing under dyadic rescaling, then
allow us to obtain such a confinement estimate almost
surely at arbitrarily small scales about $z$.

\par\smallskip
\noindent\textit{Step 4. Almost sure convergence of
whole-plane flow lines.}
Fix $T>0$. We first apply Step~3 to control the
approximating trajectories near $z$. We then cover the
remaining portion of $\eta[0,T]$ by finitely many short
arcs with overlapping time intervals. Applying Step~2
successively, we require the trajectories to approximate
each arc closely enough to enter the disk associated with
the next arc. Since the overlaps are chosen in the time
parametrization of $\eta$, this procedure ensures the
correct order of traversal even at self-contacts.
Taking the diameters of the arcs and their neighborhoods
arbitrarily small gives convergence in the Fr\'echet
metric on finite segments.

Finally, to establish convergence of the entire ray,
we need to rule out returns to a bounded set after the
approximating trajectory has traveled sufficiently far
away. We do so by constructing a transverse trajectory
which any such return would force the approximating
trajectory to cross twice. This is impossible since
the transverse trajectory separates the plane and all
crossings have the same sign.

\par\smallskip
\noindent\textit{Organization of the paper.}
Sections~\ref{sec:inputs}--\ref{sec:follow} carry out the four
steps above, respectively, and prove Theorems~\ref{stable}
and~\ref{main}. In Section~\ref{intrinsic} we deduce stability of
the flow-line map (Theorem~\ref{version}).

\section{Local approximation away from the starting point}\label{sec:inputs}

In Sections~\ref{sec:inputs}--\ref{sec:follow} we replace the whole-plane
field $h$ by $h+\chi\theta$, which has the same law modulo $2\pi\chi\Z$.
Thus we take $\theta=0$ and abbreviate
$\eta=\eta_z^0$, $\gamma_y^\eps=\gamma_y^{\eps,0}$ and
$V^\eps=V_0^\eps$. We write $B_r=B_r(z)$ unless another center is specified.

Our first goal is to approximate a short piece of $\eta$ around
any given time $t>0$. Here we are free to choose the starting
point of the smooth trajectory. We will also need smooth
trajectories which cross the piece at a prescribed relative
angle to detect the order of traversal.

\begin{prop}[Local approximation and transverse tests]\label{interior}
Fix $0<\beta<\pi$. Almost surely, every $t>0$ has an open time
neighborhood on which each compact subarc of $\eta$ can be
approximated in $d_F$ by segments of trajectories of $V^\eps$
as $\eps\downarrow0$ through all positive values. For
$\kappa\leq8/3$ this holds on every compact time interval
away from the root.

Moreover, in every open time interval of the ray there is a
subarc $J$ and a test arc $P$ of intersection degree one in
the sense of \eqref{sign} below, with $P^\eps\to P$ in $d_F$,
where $P^\eps$ is a segment of a smooth whole-plane trajectory
of relative angle $-\beta$ at the same radius $\eps$.
These assertions hold simultaneously for any prescribed
countable set of test angles.
\end{prop}

We transfer both assertions from the boundary setting. We first
compare the curves, then couple the fields near a common arc.
At a self-contact we carry out this construction separately for
each visit.

\subsection{Two results for boundary-emanating flow lines}
Let $H$ be the sum of a zero-boundary GFF in $\HH$ and
$m(u)=\lambda(1-2\arg(u)/\pi)$. Write $\xi$ for the ordinary
chordal flow line from $0$ to $\infty$. For smoothing at the boundary
extend the centered field oddly and the mean evenly. In the interior
this prescription is ordinary convolution as soon as the mollifier
fits in the domain. We use two results of Fan and Tu \cite{FT}.
Their initial direction is measured from the positive real axis, so
our angle zero corresponds to their initial direction $\pi/2$.
We apply both results in translated half-planes, keeping the same
physical smoothing radius.

\smallskip
\noindent\textbf{Input A (almost sure approximation, \cite[Theorem~2]{FT}).}
Almost surely the smooth paths from $0$ converge to $\xi$ locally
uniformly in capacity time as $\eps\downarrow0$ through all positive
values. The paths are proper simple chords of infinite capacity. In
particular each compact interior subarc has oriented
approximating segments.

\smallskip
\noindent\textbf{Input B (signed tests, \cite[Section~7.2, Lemma~17]{FT}).}
Fix $0<\beta<\pi$. On an extension of the probability space, every
nonempty open interval of $\xi$ contains a compact subarc $J$ with a
test arc $P$ for which
\begin{equation}\label{sign}
 \deg\big((s,t)\mapsto J(s)-P(t),\ \operatorname{int}(I_J\times I_P),0\big)=1.
\end{equation}
Here $I_J,I_P$ are the parameter intervals and the difference is
nonzero on the boundary of their product. The two arcs lie compactly
in a disk on which the test field equals $H-\beta\chi$.
The countably many test fields are obtained by conditional completion
and each marginal is absolutely continuous with respect to the ordinary
chordal law at its own root. Thus Input A applies to all the tests.
At a smooth transverse zero the local degree in \eqref{sign} is
$\operatorname{sgn}\det(P',J')$.

We use these inputs simultaneously for countable lists of
fields with absolutely continuous marginals and test angles
including $\pi/2$. The sign convention in \eqref{sign} will
also be used when the first arc is a segment of a whole-plane ray.

\subsection{Comparing the laws of whole-plane and boundary-emanating flow lines}\label{sec:passages}

Call a compact time interval \emph{fresh} if the segment on it is
simple and, except for the initial point, misses the entire trace
preceding that interval. We will compare an oriented piece of a
fresh interval with part of an ordinary chord. The earlier history
of the ray may contain loops.

\lead{Stopping and marking.}

Fix a rational log-capacity time $s$, bounded open sets $E,F$ that
are finite unions of rational rectangles with $\overline E\subset F$,
and a horizontal half-plane $D$ containing $\overline F$ in its
interior. Use rational boundary heights and one fixed chordal root
on each boundary. Take $z\in E$. Until Section~\ref{sec:visits}
work in log-capacity time and let $T$ be the first
exit of the whole-plane path from $F$. Write $K_s$ for the filled
hull at $s$. Restrict to the event $\mathcal A$ given by
\[
 K_s\subset E,\qquad s<T,\qquad
 \eta[s,T]\text{ is simple},\qquad
 \eta((s,T])\cap K_s=\varnothing .
\]
Include in $\mathcal A$ the condition that $[s',s]$ is fresh for some rational $s'<s$.
When $T\leq s$ the event is declared false without consulting any
later data.
In comparing continuations we first condition on the full Loewner
history through $s$, including the driving and force points, and
then restrict the resulting measure. We use $K_s$ to specify the
domain.

Let $M$ run from the last visit to $\overline E$ before $T$ through
$T$, in forward order. On $\mathcal A$ it lies on the new slit.
When this event has positive probability write $\mu$ for the law
of the whole ordered stopped path $P_1$ and $M$ conditional on
$\mathcal A$. This includes the trace inside swallowed components.
All the restrictions are measurable at $T$.

For the ordinary chord $\xi$ in $D$ from the chosen $x\in\partial D$
to $\infty$, wait for a hit of $\overline E$, then for the next hit
of $F^c$, and repeat. At each completion
retain the segment since the last inner hit. Write $T_j$ for the
$j$th completion time and $M_j$ for the retained oriented segment,
omitting missing completions. Each $T_j$ is a stopping time.
The left endpoint of $M_j$ generally is not.

Let $\nu$ be the following finite measure on marked chordal prefixes,
with $\xi$ now denoting the chord in $D$,
\[
 \nu=\sum_{j\geq1}2^{-j}
 \mathcal L\big((j,\xi[0,T_j]),M_j\,;\ T_j<\infty\big).
\]
Here a law restricted to an event has its original mass. We keep the
index $j$ as part of the stopped prefix, so that conditioning on a
prefix always specifies the stopping rule. Write $\nu_M$ for the
marginal on the marked arcs.
For disintegration use a canonical parametrization. For compact
$F$ on the sphere set
\[
 w(F)=\sum_{i\geq1}2^{-i}\exp(-\dist_{\sph}(p_i,F)),
\]
where $(p_i)$ is dense. This is continuous in Hausdorff distance and
strictly increasing under strict inclusion. On each simple arc the
value on successive prefixes, rescaled affinely to run from zero to
one, is a continuous strictly increasing clock. Inverting it gives
a Borel representative. The normalized simple paths form a Borel
subset of continuous path space, and the hitting and last-visit
operations are measurable there.

\begin{prop}\label{passage}
For each of the above choices with positive mass,
$\mu_M\ll\nu_M$.
\end{prop}

\begin{proof}
We use the following stopping convention for local absolute continuity.
If two chordal configurations agree near the initial prime end, their
laws up to leaving a common neighborhood away from both targets are
mutually absolutely continuous \cite[Proposition 3.2]{Dub}.
We can exhaust by such neighborhoods. Thus the comparison holds on
stopped pieces that stay clear of the changed boundary and the two
targets. In a rough slit domain we first uniformize the larger domain,
so the shared boundary at the initial prime end is straight in the
comparison chart. Localization may also be done with the Loewner time
bounded and the marked points separated from the driving point.

\smallskip
\noindent\emph{From the whole-plane path to a chord.}
Condition on the history at $s$ and put $K=K_s$, $p=\eta(s)$.
In $\widehat{\C}\setminus K$ the continuation before restriction
is radial $\SLE_\kappa(2-\kappa)$ targeted at $\infty$, with its
inherited boundary force point \cite[Section 2.1]{IV}.
Since $s$ is deterministic, the force point is almost surely
distinct from the driving point by Section~\ref{introsetup}.
In the exterior chart the
continuation on our event is a simple slit meeting the old boundary
only at its start. It cannot swallow the old force prime end.

Given the history through $s$, enumerate simple polygonal paths
starting on $\partial D$ and otherwise in $D$, with vertices in
fixed countable dense sets on $\partial D$ and in $D$, respectively.
Truncate each at its first hit of $K$, discarding paths that miss
$K$ or first hit it at $p$. This gives a countable family of cuts
$L$ fixed before the continuation is sampled.

On $\mathcal A$ at least one such cut stays a positive distance
from the new slit through $T$. Indeed, the complement on the sphere
of $K$ together with the new slit is connected, as is seen in the
exterior chart by removing a simple slit attached at one end.
A short exposed portion just before $s$ has a two-sided neighborhood
disjoint from the continuation. To see this, use the fresh interval
$[s',s]$ and work strictly inside it. Its interior is an attached
slit in the exterior at $s'$, with no region filled on either side.
Reach one side of a small topological rectangle across this portion
from $\partial D$ in the complement, then cross the rectangle.
For the access path one can take the part after the last entrance
into $D$ from outside. The crossing persists under simple polygonal
approximation with vertices in the chosen sets. We make the stopped
comparisons below separately for each fixed cut and then restrict
to its avoidance. Only at the end do we take the countable union
over cuts.

The domain $G=D\setminus(K\cup L)$ is simply connected, whereas
$D\setminus K$ alone is doubly connected. We compare the continuation
through $T$, restricted to the avoidance event for this cut, with an
ordinary chord in $G$ from $p$ to $\infty$ in two steps.

First keep the larger domain $\widehat{\C}\setminus K$. Map it to
$\disk$ with the radial target at zero, then map $\disk$ to $\HH$
with the tip at zero and an auxiliary boundary prime end sent to
infinity. Choose this end distinct from the tip and the inherited
force point. To apply \cite[Theorem 3]{SW}, append a force point at
the radial target of weight
\begin{equation}\label{radialweight}
 \rho_{\rm int}=(\kappa-6)-(2-\kappa)=2\kappa-8 .
\end{equation}
This point has no effect in radial coordinates. The two weights now
sum to $\kappa-6$. In chordal coordinates the old target becomes an
interior marked point. Write $W_s$ for the driving point, $O_s$ and
$Z_s$ for the Loewner images of the boundary and interior force
points, and $b_s$ for the resulting drift of $W_s$ in chordal time.
Stop at
\[
 \sigma_n=n\wedge\inf\{s\geq0:
  |b_s|\geq n\ \text{or}\
  \min(|W_s-O_s|,|W_s-Z_s|)\leq n^{-1}\}.
\]
On each such interval Girsanov removes the bounded drift. In
particular the sign of $\rho_{\rm int}$ causes no integrability
problem. On $\mathcal A$, through the outer hit the simple continuation touches the
old boundary only at its start and swallows neither marked point.
It stays away from the auxiliary target, so its chordal time is
finite. Continuity and compactness therefore place the whole piece
strictly before $\sigma_n$ for some $n$. This gives domination by
the ordinary chordal law aimed at the auxiliary end.

Next change the domain to $G$ and the target to $\infty$. In the
chart of the larger domain the configurations agree across a boundary
interval about the starting point. The prefix to be compared stays
away from both targets and from the changed boundary. Cover such
prefixes by a countable family of common neighborhoods, each meeting
the old boundary only in a single interval about the start. One may
take a small half-disk there and thicken the remaining compact portion
with finitely many interior disks. On the event that the outer hit
precedes exit from the chosen neighborhood, the stopped comparison
of \cite[Proposition 3.2]{Dub} applies. Taking the union proves the
claimed domination on the avoidance event.

\smallskip
\noindent\emph{Changing the starting point.}
Let $\mathcal N$ be a $\nu_M$-null set. Almost surely the chord
in $D$ has no outward passage in $\mathcal N$. By reversibility
\cite[Theorem~2.1]{Zhan}, the chord from $\infty$ to $x$ has no inward passage
whose reversal belongs to $\mathcal N$. The complete traversals
are precisely the components of the inverse image of the open set
$F\setminus\overline E$ whose ends lie on opposite boundary sets,
with the specified orientation. Between the last inner visit
and the next outer hit the trace lies in this open set. Conversely
each such outward component ends at the first outer hit following
an inner visit since the preceding completion. The positive gap
between the two closed sets precludes accumulating complete passages
on a compact time interval.

Compare this reversed chord with the chord in $G$ from $\infty$ to
$p$. Since $K\cup L$ is bounded, inversion at $x$ makes the two
domains agree near the common starting prime end and sends the
target $x$ to infinity. For a
fixed $j$ let $S_j$ be the completion time of the $j$th inward
passage, starting with an outer hit and interchanging the two sets
in the successive hitting rule. On $\{S_j<\infty\}$ the chord in $G$
up to $S_j$ is disjoint from $K\cup L$ and $x$. Indeed it avoids its
boundary before reaching $p$, which is strictly inside $E$.
As above, cover these stopped paths by countably many common
neighborhoods $U$ whose closures stay away from both targets.
For each $U$ the event that $S_j$ precedes exit from $U$ and the
reversed mark lies in $\mathcal N$ is measurable from the exit-stopped
path. It is null for the chord in $D$, hence also for the chord in
$G$. Take the union over $U$ and $j$.
Reversing the chord in $G$ back from $p$ to $\infty$ shows that
none of its outward passages belongs to $\mathcal N$. This applies
in particular to its first one. The forward comparison and integration
over the stopped histories at $s$, followed by normalization, finish the proof.
\end{proof}

\begin{remark}
The reversal argument has been used only for the marginal on arcs.
All subsequent conditioning is on forward prefixes through completion
times. Conditioning instead on being the last crossing of a completed
chord would give information about its future.
\end{remark}

\subsection{Matching the underlying fields}\label{sec:fields}

The comparison of fields will be local. We first couple forward
prefixes to have the same mark, then compare the conditional fields
on a neighborhood of a compact part of that mark. The neighborhood
may depend on both prefixes. The field on the whole half-plane is
never used as an observation in this comparison.

\lead{Coupling the two stopped prefixes.}
Let $P_1$ be the whole-plane prefix through $T$ and $P_2$ a chordal
prefix including its completion index. Keep the notation $\mu$ for the
normalized restricted law from Section~\ref{sec:passages}. Proposition~\ref{passage} allows us to define
a probability measure
\begin{equation}\label{markweight}
 d\widehat\nu(P_2,M)
 =\frac{d\mu_M}{d\nu_M}(M)\,d\nu(P_2,M).
\end{equation}
Its mark marginal is $\mu_M$. On the space of two prefixes and one
mark take the coupling
\begin{equation}\label{prefixpair}
 \Pi(dP_1,dP_2,dM)
 =\mu_M(dM)\,\mu(dP_1\mid M)\,\widehat\nu(dP_2\mid M).
\end{equation}
Write $h_1$ for the whole-plane field and $h_2$ for the ordinary
chordal field in $D$. For each prefix we take the conditional field
kernel from its original forward law. This is valid for $P_2$ under
$\widehat\nu$ since the factors $2^{-j}$ and \eqref{markweight} are
measurable at completion. Likewise $\mathcal A$ is measurable at
$T$. The auxiliary conditioning on the Loewner history at $s$
in Proposition~\ref{passage} has already been integrated out.
For $P_1$ we use the conditional field law given the entire ordered
prefix at the stopping time $T$ in \cite[Theorem 1.1]{IV}.
There is no conditioning on the choice of a successful cut, on
future visits or on the terminal shape of the full path.

\lead{A single height lift on the two banks.}
\begin{lemma}\label{localfield}
For $\Pi$-almost every matched pair and every compact subarc $J$ of
the relative interior of $M$, there is a bounded open neighborhood
$V\Subset D$ of $J$ such that
\[
 \mathcal L([h_1|_V]\mid P_1)\ \sim\
 \mathcal L([h_2|_V]\mid P_2).
\]
Here brackets denote reduction modulo a single additive constant in
$2\pi\chi\Z$, and $\sim$ denotes mutual absolute continuity.
The notation means that we first fix the prefixes and $V$, then
restrict the two original conditional field laws to $V$.
\end{lemma}
\begin{proof}
Let $p$ be the terminal tip. Write $\Omega_1=\widehat{\C}\setminus K_T$,
where $K_T$ is the filled hull at $T$,
and $\Omega_2=D\setminus P_2$. In set operations $P_i$ denotes
the trace. Since the slit added after $s$ is simple and avoids
$K_s$ after its start, $K_T=K_s\cup\eta[s,T]$. We keep the
history of the swallowed components when conditioning, and use
only the exterior for the comparison. We first identify
the common slit and its prime ends. We will choose the observation
disks after comparing the tip charts.

Choose two points $a_0,a_1$ of $M$, in that order, strictly between
its initial point and $J$. The compact terminal arc $M[a_1,p]$
misses $K_s$ and both earlier traces up to $a_0$. Here the brackets
denote the segment between the indicated points in traversal order.
By straightening $M$ in the plane, take a thin neighborhood of
$M[a_1,p]$ disjoint from these three compact sets. Within this
neighborhood the two domains have precisely the same slit. At an
interior point of the slit there are two local sides, identified
by the orientation of $M$. At $p$ the two sides meet at one prime
end. Thus the right bank from $a_1$ to $p$ and the left bank back
to $a_1$ give a single compact interval of prime ends common to the
two domains. The margin between $a_0$ and $a_1$ lets us extend the
identification a little past both ends of this interval.

\smallskip
\noindent\emph{The means in tip coordinates.}
In the respective exterior domains the conditional fields are Dirichlet
GFFs plus harmonic means $m_i$ by \cite[Theorem 1.1]{I} and
\cite[Theorem 1.1]{IV}. Choose a real lift for the whole-plane
mean. Let $f_i:\Omega_i\to\HH$ take $p$ to zero, with the left
and right banks going to the negative and positive sides of zero.
For $f_2$ take the centered chordal Loewner map. For $f_1$ take the
whole-plane exterior-disk map $g$ followed by a M\"obius map $A$
sending the driving point to zero and the current force prime
end to infinity.
In a common neighborhood of the terminal slit we claim that
\begin{equation}\label{tipform}
 m_i(w)=m(f_i(w))-\chi\arg f_i'(w)+u_i(f_i(w))+2\pi\chi k_i,
 \qquad m(v)=\lambda\big(1-2\arg(v)/\pi\big),
\end{equation}
where $k_i\in\Z$ and $u_i$ extends harmonically across the relevant
real interval with boundary value zero. For the chordal mean this is
the usual formula with $u_2=0$.

To check the whole-plane formula, use the winding data in
\cite[Figures 1.9 and 3.4 and the limit following (3.6)]{IV}.
In the exterior-disk chart write the mean in physical
coordinates as $H\circ g-\chi\arg g'$. Parametrize the unit circle
by $e^{it}$ with a continuous angular lift cut at the force prime end.
This end remains on the old boundary throughout the new slit,
so the angular cut misses the two observed banks.
Writing $\lambda'=\lambda-\pi\chi/2$, the two boundary values of $H$
on the right and left banks, respectively, are
\[
 \lambda'+\chi t,\qquad -\lambda'+\chi(t-\pi)
\]
up to the same period shift. Indeed on the right bank the forward
tangent is counterclockwise along the circle and on the left bank it
is clockwise. Their turns from the upward vertical are $t$ and
$t-\pi$, with the relative lift fixed by the tip winding convention.
The map $A$ sends the clockwise unit tangent to the positive real
direction. Thus $\arg A'(e^{it})=\pi/2-t$ with a continuous choice
on this arc. Adding $\chi\arg A'$ to $H$ gives $\lambda$ on the
right and $-\lambda$ on the left. After subtracting $m$ in the
half-plane chart the remainder is bounded near zero and vanishes
on both neighboring real intervals. Odd reflection and removability
at zero give the asserted $u_1$. All arguments of derivatives here
are taken locally along the connected terminal neighborhood.

\smallskip
\noindent\emph{Comparing the two branches.}
Set $F=f_2\circ f_1^{-1}$ on the common part of the charts. The
prime-end identification gives a continuous boundary correspondence
on an open real interval containing the image of both retained
banks and zero. Both chart poles lie outside this interval of prime
ends. Schwarz reflection of $F$ and its inverse gives a conformal
extension across the interval, with $F(0)=0$ and $F'>0$ there.
With $v=f_1(w)$, subtraction in \eqref{tipform} gives
\begin{equation}\label{meancomparison}
\begin{aligned}
 m_1(w)-m_2(w)
 &=\frac{2\lambda}{\pi}\arg\frac{F(v)}{v}+\chi\arg F'(v)\\
 &\quad+u_1(v)-u_2(F(v))+2\pi\chi k
\end{aligned}
\end{equation}
for one $k\in\Z$. Indeed $F(v)/v$ has removable value $F'(0)>0$
at zero. Both $F(v)/v$ and $F'(v)$ are positive on the entire real
interval, so their arguments can be chosen to vanish there.
The chain rule on the connected slit neighborhood accounts for just
one integer $k$. In particular the arguments of $F(v)$ and $v$
in $\HH$ both tend to $\pi$ on the negative bank, and the quotient
has positive limit even at zero.

Now choose nested topological disks $V\Subset V_0\Subset D$
containing $J$ and $p$. In the straightened coordinates take thin
rectangles extending a little beyond the tip, with their upstream
edges between $a_1$ and $J$. Compactness of the retained prime-end
interval lets us take the rectangles thin enough for the preceding
comparison to hold along the entire slit in $V_0$. In each disk
the slit enters once and ends at $p$. Thus
\[
 U=V\setminus P_1=V\setminus P_2
\]
is simply connected, and $\Omega_1\cap V_0=\Omega_2\cap V_0$.
The part beyond the tip connects the two banks inside $U$. After
subtracting $2\pi\chi k$ from $m_1$ the difference of the means
tends to zero at every common boundary point in $V_0$, including
$p$. Independent shifts on the two banks would not suffice.

\smallskip
\noindent\emph{Boundary absolute continuity.}
Apply the boundary comparison \cite[Proposition 3.4(ii)]{I} to the
two domains with observation set $U$ and neighborhood $V_0$. To work
with planar domains apply the same M\"obius map to both, with pole
on the common passage outside $\overline{V_0}$. Both image domains
are simply connected planar domains and the image of $U$ is bounded.
Here we transport scalar Gaussian fields and their means by composition.
The whole-plane slit field is understood at infinity
using the bounded harmonic extension in the exterior-disk chart
and the branch of $\arg g'$ normalized there.
The centered Dirichlet laws are conformally invariant. The vanishing
of the mean difference is preserved and all hypotheses of the
boundary comparison hold. Pulling back and reducing modulo the
period gives
\begin{equation}\label{offtrace}
 \mathcal L([h_1|_U]\mid P_1)\sim\mathcal L([h_2|_U]\mid P_2).
\end{equation}
This single application compares the joint fluctuations on both
banks. Equivalently one may first condition on the admissible
local-set harmonic data. The conclusion survives averaging such
kernels because, for the fixed pair of prefixes, they are all
equivalent to the same chordal reference law.

\smallskip
\noindent\emph{Across the trace.}
We now pass from $U$ to $V$. Put $d=1+\kappa/8$. The part of
the common slit in $\overline V$ lies in a compact chordal prefix,
including its terminal point. The area of its $u$-neighborhood
is $O(u^{2-d})$ by \cite[Theorem 1.1]{LR}. Indeed each finite
completion precedes some integer capacity time, and this property
persists under \eqref{markweight} and \eqref{prefixpair}.
Both full fields almost surely have local distributional regularity
$C^{-s}$ for every $s>0$. In particular on compact sets their
pairings with smooth bumps of scale $u$ and bounded rescaled
$C^3$ norm are $O(u^{2-s})$. This usual GFF bound follows, for
example, by applying Gaussian tails to compactly supported wavelet
coefficients at dyadic scales, whose variances for $L^2$-normalized
mean-zero wavelets are $O(u^2)$ by the logarithmic kernel.
These full probability properties persist under disintegration
for almost every prefix.

If two such realizations agree off the arc after alignment of the
period, their difference $S$ is supported there. In a grid partition
of unity of mesh $u$ only $O(u^{-d})$ squares meeting the arc can
contribute to $S(f)$ for a fixed test $f$. Thus
\[
 |S(f)|\leq C_f u^{2-d-s}\longrightarrow0,\qquad 0<s<\min(1,2-d) .
\]
One may take dyadic $u$. Thus restriction to $U$ is injective
modulo the period on a common full-measure Borel class of distributions
on $V$. Its inverse on the image is measurable by the Borel injection
theorem. For the quotient one can take representatives by reducing
the pairing with a fixed unit-mass test in $U$ to $[0,2\pi\chi)$.
Applying this inverse to \eqref{offtrace} proves the lemma.
\end{proof}

\lead{Localized joint absolute continuity.}
Fix $J=M[s,t]$ for rational $0<s<t<1$ in the normalized clock.
Let $(V_n)_{n\geq1}$ enumerate the finite unions of rational disks
compactly contained in $D$. For each $n$ put
\[
 K_i^n(P_i,\cdot)=\mathcal L([h_i|_{V_n}]\mid P_i),\qquad i=1,2 .
\]
These are kernels on standard Borel spaces. For $\Pi$-almost every
pair let $N$ be the least $n$ for which
\begin{equation}\label{select}
 J\Subset V_n,\qquad K_1^n(P_1,\cdot)\sim K_2^n(P_2,\cdot).
\end{equation}
Such an $n$ exists by restricting the conclusion of
Lemma~\ref{localfield} to $J\Subset V_n\Subset V$. This choice is
measurable. For probability measures $K,L$ on any one of these spaces,
$K\ll L$ is equivalent to the following countable test on a generating
algebra. For each integer $l\geq1$ there exists $m\geq1$ such that
$L(B)<1/m$ implies $K(B)\leq1/l$ for every algebra set $B$.
Sufficiency follows by approximating measurable sets in $K+L$ measure.
Apply the test in both directions and assign a default on the null
exceptional set.

Write $X=(P_1,P_2,M)$. On the space with coordinates $(X,n,f)$,
where $f$ is a field modulo the period on $V_n$, define
\[
 \Lambda_i(dX,dn,df)=\Pi(dX)\,\delta_{N(X)}(dn)\,K_i^n(P_i,df).
\]
By \eqref{select} and integration of null sections,
\begin{equation}\label{jointac}
                     \Lambda_1\sim\Lambda_2 .
\end{equation}
This is the localized comparison. It keeps the selected neighborhood
as a coordinate and uses the common prefix coupling. It requires no
absolute continuity of the fields on the entire half-plane.

Let $Q_n(P_2,f,\cdot)$ be the conditional law of the full chordal
field and curve given the indexed prefix $P_2$ and the restriction
$[h_2|_{V_n}]=f$, under the original marked chordal measure normalized
to have mass one. Append this same kernel $Q$ to each law in
\eqref{jointac}. Then $\Lambda_1 Q\ll\Lambda_2 Q$.
Under $\Lambda_2$, given $X$, the index $n$ is fixed before sampling
$f$. For each such $n$, integrating $Q_n$ against $K_2^n(P_2,df)$
recovers the original chordal kernel given $P_2$. This identity holds
simultaneously for all $n$ by countability. Thus the completed chordal
pair under $\Lambda_2 Q$ has the marked law reweighted by
\eqref{markweight}. Its unmarked marginal is absolutely continuous
with respect to the ordinary chordal pair law, and the same holds
under $\Lambda_1 Q$.

Equivalently, sample $X$ by \eqref{prefixpair}, then the original
whole-plane pair conditionally on $P_1$, and use its actual restriction
$f=[h_1|_{V_N}]$ to sample the chordal completion by $Q_N$. This preserves
the whole-plane law conditional on $\mathcal A$. The identities specifying the
chordal prefix and its restriction hold under $\Lambda_2 Q$, hence
under $\Lambda_1 Q$. We have therefore coupled the two pairs with
the same oriented mark and
\begin{equation}\label{fieldmatch}
                [h_1|_{V_N}]=[h_2|_{V_N}]
                \qquad\text{almost surely}.
\end{equation}

\subsection{Local approximation at self-intersections}\label{sec:visits}

We return to exponentiated capacity. A representation consists of
a completed ordinary chordal pair whose law is absolutely continuous
with respect to the usual joint law. It matches the oriented arc
up to an increasing change of time, with the fields equal modulo
one period on an open neighborhood of that arc.

\begin{lemma}\label{fresh}
For each fixed root, almost surely every point strictly inside a fresh interval
has a smaller time neighborhood realized as an oriented subarc of
an ordinary chord with an absolutely continuous chordal completion,
whose field agrees with $h$ modulo the period in a neighborhood of
the subarc. These realizations can be taken from a countable family
on an extension of the probability space.
\end{lemma}

\begin{proof}
Use the coupling in Section~\ref{sec:fields} for each rational
compact subinterval of the mark clock and each choice in
Section~\ref{sec:passages}. Disintegrate it over the original
whole-plane pair on $\mathcal A$. On $\mathcal A^c$ use an
independent ordinary pair and disregard it for matching. Each
resulting pair has absolutely continuous marginal. The countably
many kernels may be sampled together conditionally on the original
pair. Thus no assertion about absolute continuity after choosing a
visit from an uncountable family is required.

To see coverage, choose a rational log-capacity time $s$ strictly inside the
fresh interval before the visit, and a later time beyond the visit
in the same interval.
The new arc after $s$ lies in the exterior of $K_s$ by Loewner
growth and freshness. Take $E$ tightly around $K_s$ so that it
misses the compact segment from just before the visit through the
later time. Choose $F$ containing $\overline E$ and the prefix
through just after the visit, but missing the later point. The
visit is then in the relative interior of the mark.
A rational compact subinterval of the mark clock contains the
visit in its interior. The same construction covers any given
compact subinterval strictly inside a fresh interval by taking
$s$ before its left end and the later point beyond its right end.
\end{proof}

\begin{prop}\label{local}
Almost surely every time $t>0$ of $\eta$ has an open interval about
it with the representation of Lemma~\ref{fresh}. This is a statement
in the time parameter, even at a multiple point of the trace.
\end{prop}

\begin{proof}
For $\kappa\le 8/3$ use simplicity and Lemma~\ref{fresh}. Suppose $\kappa>8/3$ and
translate the root to zero for this proof. We will apply
Lemma~\ref{fresh} simultaneously to the countable set of rational
roots in these coordinates. The ray never returns to zero, since it
makes arbitrarily early clean loops surrounding zero and thereafter
grows in the exterior \cite[Section 3.2.2]{IV}. Between successive
visits to a point it must wind around zero
\cite[proof of Proposition 3.31]{IV}. Thus it is locally injective
in time away from the root, since each sufficiently short time
interval has image in a disk missing zero.

\smallskip
\noindent\emph{A countable family of fresh stopping times.}
Use exponentiated whole-plane capacity. For each closed disk $B$
with rational center and radius missing zero and each integer $M$
with $B\subset B_M(0)$ put
\[
 \tau_{B,M}=\inf\{s:\eta(s)\in B\}
       \wedge\inf\{s:|\eta(s)|=M\}.
\]
These stopping times are positive and almost surely finite by
continuity and transience. Their tips are fresh. Any earlier visit
to the same point would already have triggered the stopping rule.
This verifies the stopping-time hypothesis of
\cite[Lemma 3.11]{IV} before we choose which visit to represent.

For each such $\tau$ let $\sigma,\zeta$ be the endpoints of its
tail \cite[Section~3.2.1, Figure~3.5]{IV}. The time $\tau$ lies in the open tail
by local injectivity and separation of its tip from the compact
past outside a short time interval about $\tau$. Given the prefix
through $\zeta$, use $\eta(\tau)$ as the target point if it is
singly visited by this prefix. Otherwise choose the first rational
time in a fixed enumeration in $(\sigma,\zeta)$ whose point is
singly visited by the prefix. Such a time exists because the open
tail avoids its past and only the terminal point can be repeated
at $\zeta$. Both the target and a sequence of rational roots off
the prefix tending to it can be selected measurably from that
prefix. Apply \cite[Lemma 3.11]{IV} with these choices for every
positive rational radius. Impose all the resulting almost sure
assertions simultaneously over $B,M$ and the radii.

\smallskip
\noindent\emph{Representing a particular visit.}
Now fix any $t>0$ and a simple time interval about $t$. Strictly
before $t$ in this interval there is an open subarc visited only
once by the full ray. Indeed, take a nondegenerate compact interval
of times there. Only a compact range of times outside the larger
interval can hit its image, by transience and separation from zero.
Cover those outside times by finitely many compact intervals of
injectivity disjoint from the chosen compact interval. Each gives
a closed intersection with empty relative interior on the chosen
arc. Otherwise the two simple arcs share an open subarc, and on
the later traversal the hull would fail to grow over a nontrivial
time interval, contradicting strict capacity growth. Removing the
finite union leaves the desired open subarc.

Choose a disk $B$ from the family meeting this subarc and missing
the trace outside it. This is possible by properness at a singly
visited point. Choose $M$ so large that the disk is hit before
exit from $B_M(0)$. The point $\eta(\tau_{B,M})$ is now singly
visited by the entire ray, so it was the target used above.
Choose a rational radius so small that the ball about this point
meets the full ray only in the selected earlier subarc, strictly
inside the open tail, and misses the trace of a compact time
neighborhood of $t$. Here again we use properness and the unique
visit to the center.

The simultaneous event supplies a rational $w$ whose line stays
in this ball up to clean merger. The incoming line first meets the
full ray at this same contact, since the ball contains no other
part of the ray. The relative height is zero, so the paths agree
thereafter by \cite[Theorem 1.7]{IV}. The head of the line from
$w$ misses the chosen neighborhood of the visit at $t$, and its
part from merger through a little beyond $t$ is simple. A smaller
time interval about this visit is therefore fresh for the line
from $w$. Lemma~\ref{fresh} at that root gives the claimed
representation. All choices depending on the future were made
after taking the countable intersection.
\end{proof}

\subsection{Local approximation and transverse flow lines}
We can now apply both boundary results on the time intervals
provided by Proposition~\ref{local}.

\begin{proof}[Proof of Proposition~\ref{interior}]
Work inside one of the countably many completions constructed
above. Take a compact subarc $J$ with a little extra room at both
ends of the desired passage.
Choose $J\subset W\Subset V_N$ with $W$ open. By \eqref{fieldmatch}
the two smooth angle-zero fields coincide on $W$ whenever
$\eps<\dist(\overline W,\C\setminus V_N)$. Input A applies to
the completed chordal pair by absolute continuity. Its approximating
segments eventually stay in $W$ and hence solve the whole-plane
equation \eqref{ode}. The coupling is independent of $\eps$ and no
conformal change is applied to a mollification.

For Input B choose the first arc in a smaller interval inside the
matched neighborhood. If the test leaves that neighborhood, the
compact set of its parameter values meeting the first arc is covered
by finitely many disjoint closed intervals mapped into the common
neighborhood and the matching disk, with endpoints off the first
arc. This follows by taking a finite interval cover with closures in
the open preimage and merging overlaps. By excision and additivity
at least one restricted degree is nonzero. It is positive since both
arcs have smooth approximants and each contact has determinant
$\sin\beta>0$ in the determinant convention. As the total degree
is one we can take a piece of degree one. The entire approximating
test piece solves the shifted whole-plane equation. This last fact
will be needed in Section~\ref{sec:infinity}.

Apply the construction on each countable completion with rational
compact subintervals and then restrict the matchings. For the test
in an arbitrary open interval first take a smaller represented
interval there by Proposition~\ref{local}. In the simple case the
last assertion of the proof of Lemma~\ref{fresh} supplies the longer
single segments. We may impose these conclusions for countably
many roots and angles.
\end{proof}

\section{Geometric confinement along a prescribed arc}\label{sec:local}

Proposition~\ref{interior} supplies one smooth trajectory near
a prescribed arc. We now find a disk of starting points from
which every sufficiently accurate trajectory follows a later
part of the arc. The disk will remain fixed as the accuracy
increases.

Let $\xi$ be a boundary flow line with field $H$ as in
Section~\ref{sec:inputs}, possibly in a translated half-plane.
We assume only that the law of $(H,\xi)$ is absolutely
continuous with respect to the ordinary boundary law. Suppose that $H$ and $h$
agree modulo a single period on a relatively compact neighborhood
$V$ of a compact interior arc of $\xi$. We impose no other
condition on the coupling of the fields.

\begin{prop}[Local passage]\label{pass}
Almost surely the following holds. Let $I_1,I_2$ be open time
intervals with disjoint closures strictly inside the given arc,
with $I_1$ preceding $I_2$. Fix $b<c$ with $[b,c]\subset I_2$,
and let $W\Subset V$ be an open neighborhood of
$\xi[\inf I_1,\sup I_2]$.
There is a disk $G$ centered at a point of $\xi(I_1)$, with
$\overline G\subset W$, such that for every $\tau>0$ there
are $\eps_0,\delta_0>0$ with the following property. Every path
\eqref{steer} starting in $G$ with $\eps<\eps_0$,
$\norm u<\pi/2$ and $e_W(\gamma)<\delta_0$ visits the
$\tau$-neighborhood of each point of $\xi[b,c]$ before leaving $W$.
\end{prop}

The proof of Proposition~\ref{pass} is given in
Section~\ref{sec:passproof}. We first establish the ordering
of smooth trajectories and then use local coalescence to find
two perturbed flow lines which agree exactly on the target arc.

\subsection{Geometric properties of smooth trajectories}\label{sec:orderleaves}
We begin with two consequences of the existence of a global
real lift of the direction field.

\begin{lemma}\label{leaves}
For each $\eps>0$ every complete trajectory of \eqref{ode} is a proper
embedded line. Two such lines at the same radius whose angles differ
by an element of $(0,\pi)$ intersect at most once.
\end{lemma}
\begin{proof}
Unit speed gives existence in both time directions. A self-intersection
would imply a periodic orbit by uniqueness. The tangent angle of a
simple periodic orbit changes by $\pm2\pi$, whereas the global lift
$\pi/2+h_\eps/\chi+\theta$ has zero change around it.

If an orbit accumulates in a compact set at arbitrarily late times,
choose a short straight transversal through a regular accumulation
point. The flow box theorem gives infinitely many crossings of this
transversal. Choose coordinates in which the segment is horizontal and
the field points upwards along it. Between consecutive crossings close
the orbit by the intervening straight segment. The resulting Jordan
curve has total turning zero. Indeed the lifted angles at the two
crossings lie in the same translate of $(0,\pi)$ by $2\pi\Z$, and the
two corner turns cancel their difference, whether the closing segment
points left or right. This contradicts the turning theorem. Apply the
same argument in reverse time.

A proper embedded line separates the plane into two sides. The
determinant of the two unit velocities at a contact is the sine of
their angle difference. Every contact is transverse and crosses from
the same side to the other, which precludes a second contact.
\end{proof}

\begin{lemma}\label{proper}
For fixed $\eps$ every path \eqref{steer} with $\norm u<\pi/2$
is injective and proper. It meets each complete leaf of the
smooth field $-iV_\theta^\eps$ at most once.
\end{lemma}
\begin{proof}
Each transverse leaf is a proper embedded line by Lemma~\ref{leaves}.
At it the determinant of its unit tangent and the path velocity
is $\cos u\ge\cos(\norm u)>0$. In a smooth local defining
coordinate positive to the left, the derivative along the path
is therefore bounded below by a positive constant in a small
neighborhood, uniformly over the allowed angles. This holds
almost everywhere in time, hence every hit crosses strictly
from right to left. The two global sides of the leaf preclude
a second crossing. Taking the leaf through a repeated point
excludes self-intersection.

Suppose $\gamma(s_n)\to p$ with $s_n\to\infty$. Use the same
coordinate near the transverse leaf through $p$. By unit speed
the path stays in the coordinate neighborhood for a fixed
short time on both sides of $s_n$ for all large $n$. The lower
derivative bound forces a crossing in each such interval.
Choose a disjoint subsequence for a contradiction.
\end{proof}

\lead{Order of complete leaves.}
Let $V_1,V_2$ be smooth unit fields on the plane with real
angle lifts satisfying $0\le\theta_2-\theta_1<\pi$ everywhere.
For a point $x_0$ let $\ell_i$ be the complete oriented
$V_i$-leaf through $x_0$. These are proper embedded lines by
the deterministic proof of Lemma~\ref{leaves}. The forward
part of $\ell_2$ from $x_0$ lies on the closed left of $\ell_1$.
Indeed, in a smooth signed distance coordinate $r$ positive
to the left of $\ell_1$,
\[
 \nabla r\cdot V_2=\det(V_1,V_2)=\sin(\theta_2-\theta_1)
 \ge0 \quad\text{on }\ell_1.
\]
Local Lipschitz continuity gives $\dot r\ge-C|r|$ on a
smaller tube, so the negative part stays zero by Gronwall.
Apply this at any proposed first departure from the closed side.
At a positive forward time the trajectory cannot even touch
$\ell_1$ where the gap is strict, since there $\dot r>0$ would
put the preceding points on the wrong side. Interchanging the
roles gives the closed right side of $\ell_2$ for the forward
part of $\ell_1$, with the same strictness. This comparison
permits stretches of exact agreement.

\subsection{Local coalescence of flow lines}\label{sec:labels}

Let $H$ be an ordinary chordal field in a horizontal half-plane $D$
with chord $\xi$. Write $\eta^H_w$ for its angle-zero flow line
from $w\in D$.

\begin{lemma}[Locality of interior flow lines]\label{locality}
Fix $w\in U\Subset D$ with $U$ open. For both $H$ and a whole-plane
GFF, the angle-zero flow line from $w$ stopped upon exiting $U$
is almost surely the same measurable function of the field on $U$
modulo $2\pi\chi\Z$.
\end{lemma}

\begin{proof}
By the local construction in \cite[discussion preceding
Remark~3.2]{IV}, the conditional law of the stopped path given the
field is a probability kernel depending only on the restricted
field modulo $2\pi\chi\Z$. The construction uses the same kernel
in both domains. By \cite[Theorem~1.2]{IV}, the full field almost
surely determines the flow line. Hence the kernel is a point
mass for almost every restriction under either law. Reading off
its unique atom gives the desired measurable function, since the
map sending a path to its Dirac measure has a Borel inverse on
its image.
\end{proof}

Thus, whenever two such fields agree on $U$ modulo the period,
their stopped paths agree in traversal order almost surely.
We use Lemma~\ref{locality} simultaneously for countably many
deterministic roots and open sets. In particular, when a compact
initial segment lies in a random open set on which two fields agree,
we can enclose it in a finite union of rational disks whose closure
lies in that set.

\begin{lemma}[Local mergers]\label{dense}
Almost surely, near every point of the interior of $\xi$ there are
rational roots whose lines merge into $\xi$ locally. More precisely,
for any open neighborhood $G\Subset D$ of a point of an open time
interval of $\xi$, one can find $w\in G\cap(\Q+i\Q)$ whose line
meets $\xi$ in that interval before leaving $G$ and then follows
$\xi$ in the forward direction. The approach up to merger can be
required to lie in any smaller neighborhood of the chosen point.
\end{lemma}

\begin{proof}
Fix positive rational chordal capacity times $s<S$ and put
$p=\xi(s)$. We will find rational roots whose approaches to the
right bank shrink to $p$. We stop the chord at $S$ so that the
conditional law used in the comparison is explicit.

\smallskip
\noindent\emph{The field at a finite time.}
Condition on $\mathcal F_S=\sigma(\xi[0,S])$, retaining the
ordered prefix. In translated half-plane coordinates set
\[
 f=g_S-W_S,\qquad
 \widetilde H=H\circ f^{-1}-\chi\arg (f^{-1})'.
\]
With the branch from the chordal coupling, the conditional law of
$\widetilde H$ is that of a zero-boundary GFF on $\HH$ plus
$m(v)=\lambda(1-2\arg v/\pi)$ by \cite[Theorem 1.1]{I}.
The right prime end of $p$ maps to some $x>0$. A real interval
about $x$ corresponds to the right bank strictly inside the
prefix, and $m$ has boundary value $\lambda$ throughout that
interval.

Choose $w_n\in D\cap(\Q+i\Q)$ off the prefix using only
$\mathcal F_S$, with $f(w_n)=x_n+i r_n\to x$ and $r_n>0$.
For example, take the first admissible point in a fixed enumeration
whose image is within $1/n$ of $x$. Impose the conditional
flow-line rule first for all deterministic rational roots.
Up to its first boundary hit in the slit domain, the image of
the incoming line is the flow line of the transformed conditional
field \cite[discussion preceding Theorem 1.8 and Theorem 1.8]{IV}.
For large $n$ the real diameter of the half-disk of radius $3r_n$
about $x_n$ is on the specified bank. The inverse images of these
closed half-disks shrink to $p$ by boundary continuity.

Write $F_n=(f-x_n)/r_n$ and put $H_n(v)=\widetilde H(x_n+r_n v)$.
In these coordinates the incoming line starts at $i$.
Write $H_*$ for a GFF on
$\HH$ with constant boundary value $\lambda$ and
$B_j^+=B_j(0)\cap\HH$. Then
\[
 \big\|\mathcal L(H_n|_{B_3^+}\mid\mathcal F_S)
       -\mathcal L(H_*|_{B_3^+})\big\|_{\rm TV}\longrightarrow0 .
\]
Indeed $m(x_n+r_n v)-\lambda$ vanishes on the real diameter
of $B_4^+$ for large $n$. By odd reflection its $C^1$ norm on
$\overline{B_4^+}$ is $O(r_n)$ for the fixed prefix. A smooth
cutoff equal to one on $B_3^+$ and supported in $B_4(0)$ gives
a zero-boundary Cameron--Martin shift of norm $O(r_n)$.

\smallskip
\noindent\emph{A local observation at the contact.}
We construct a single event $C$ on fields restricted to $B_3^+$.
We will bound its probability for $H_*$ and then interpret it
for $H_n$ in the original domain. For $k\ge2$, recover the line
from $i$ up to its first exit from
\[
 O_k=\{v\in\HH: |v|<5/2,\ \Im v>1/k\}.
\]
Since $\overline{O_k}\subset B_3^+$, interior locality gives
these ordered prefixes as common measurable functions of the
restriction. We require that each exit be through $\Im v=1/k$,
that the increasing union of the prefixes extend continuously to
a terminal point of $\R$, and that the resulting compact trace
lie in $B_2(0)$. These are measurable conditions. For instance,
continuity at the endpoint can be tested by requiring that the
supremum over $l\ge k$ of the diameter between exits $k$ and $l$
tend to zero. Every point before the endpoint lies in $\HH$.
If the prefixes are inconsistent or any required condition fails,
the observation fails.

We also require a simple terminal segment, which holds almost
surely for a first hit. Indeed, sufficiently near contact the
path stays in a disk missing $i$. A repeated visit
before contact would require winding around $i$ by the proof of
\cite[Proposition 3.31]{IV}, applied before the boundary hit by
interior absolute continuity \cite[Remark 3.2]{IV}. The contact
itself is a first hit. The earlier compact past thus misses a small
neighborhood of the contact.

Following \cite[Figure~1.13]{IV}, take the component of $\HH$
minus this stopped trace adjacent to the right side of the incoming
line at the contact. It is simply connected since the stopped trace
is connected and attached to the real boundary.
Map the component to $\HH$, taking the contact to zero and
the adjacent incoming bank to the positive side of zero.
Normalize the chart by sending one accessible prime end on the
incoming bank to $1$ and one on the adjoining real interval to $-1$.
For these ends take the first admissible choices in fixed enumerations
of rational times on the simple terminal piece and rational points
on the real boundary. Here we use exponentiated whole-plane capacity
in the $v$-plane on each interior prefix, as permitted by interior
absolute continuity. Thus the domain, the
marked prime ends and the normalized chart are measurable functions
of the recovered trace. Their construction uses neither the future
of the original chord nor the field outside $B_3^+$. On either
side of zero, every compact subinterval sufficiently near zero has
a thin collar in $\HH$ whose pullback lies in $B_3^+$.

Let $\widehat H$ denote the field in this chart, including the
imaginary-geometry derivative correction. For a smooth probability
density $\psi$ compactly supported in one of the two intervals
and a smooth probability
density $q$ supported in $(1,2)$ put
\[
 A_j(\psi)=\big\langle\widehat H,\psi(u)2^j q(2^j v)\big\rangle,
 \qquad u+iv\in\HH.
\]
For large $j$ these are observations of the restricted field.
Use fixed smooth probability densities $\psi_m^+$ and $\psi_m^-$
supported in $(2^{-m},2^{1-m})$ and its reflection, respectively.
The final condition defining $C$ is that the iterated limit
\[
 D_{\rm obs}=\lim_{m\to\infty}\lim_{j\to\infty}
       \big(A_j(\psi_m^+)-A_j(\psi_m^-)\big)
\]
exist and equal zero. Only sufficiently large $m$ need have an
inner limit. A change of branch adds the same period to both
averages. We assign a default value to an average if its test
pulls back outside $B_3^+$. For all large $m$ and then all
large $j$ the two pullbacks are in $B_3^+$, so this convention
does not affect the observation.

First consider $H_*$. On the event of a first real hit with the
stopped trace contained in $B_2(0)$, the exits from $O_k$
increase to that hit by continuity. Condition on the stopped
local set and its harmonic data. The centered field in the
contact chart is a Dirichlet GFF. In the logarithmic normalization,
\[
 \int_{\R}G_{\HH}(u+iv,u'+iv')\,du'=2\pi\min(v,v').
\]
Consequently the conditional variance of $A_j(\psi)$ is at most
$4\pi\|\psi\|_\infty 2^{-j}$. For each fixed $m$ summability
gives almost sure convergence of the two centered averages to
zero. The conditional means converge to the corresponding boundary
averages of the harmonic function. Intersect these events over
$m$ and then let $m\to\infty$. The one-sided boundary values
have limits by the flow-line boundary rule, so $D_{\rm obs}$
equals the height difference of \cite[Figure~1.13]{IV}.

\smallskip
\noindent\emph{Infinitely many successful observations.}
Thus $C$ contains, up to a null set for $H_*$, the clean hit
event of \cite[Lemma~3.10]{IV}, of probability at least
$\rho_0>0$. Put $C_n=\{H_n|_{B_3^+}\in C\}$. The total variation
comparison yields
\[
 \liminf_n\PP(C_n\mid\mathcal F_S)\geq\rho_0 .
\]
For the fixed prefix all the $H_n$ come from a single Dirichlet
field $\widetilde H-m$. The observations for $C_n$ are supported
in $B_{3r_n}(x_n)\cap\HH$. Hence $C_\infty=\limsup_n C_n$ belongs to
the boundary germ of this field at $x$.

To see directly that the germ is trivial, take any smooth shift
compactly supported in $\HH$. It leaves all sufficiently late
observations unchanged. Thus $C_\infty$ is invariant modulo null sets
under every such shift. By the Cameron--Martin formula, the
conditionally centered indicator of $C_\infty$ is orthogonal to the
Gaussian exponentials for these shifts. They are total since the
shifts are dense in $H^1_0(\HH)$. Thus the conditional probability
of $C_\infty$ is zero or one. Since
\[
 \PP(C_\infty\mid\mathcal F_S)\geq
 \limsup_n\PP(C_n\mid\mathcal F_S)\geq\rho_0,
\]
it is one. No independence between the trials is needed.

\smallskip
\noindent\emph{Agreement with the full chord.}
Almost surely $\dist(p,\xi[S,\infty))>0$ by simplicity and
properness. For all sufficiently large $n$, the continuous
extension of $F_n^{-1}$ maps $\overline{B_3^+}$ into a disk
compactly contained in $D$ and disjoint from $\xi[S,\infty)$.
The real diameter of $\overline{B_3^+}$ maps to the prescribed right bank.
On $C_n$ the prefixes recovered in $O_k$ pull back to successive
prefixes of the actual line from $w_n$. Their terminal times in
physical coordinates are bounded by the first exit of this line
from the disk. This exit is finite by interior absolute continuity
with respect to a whole-plane ray and transience. Here we can
use disks from a countable basis and impose the exit assertion
for every rational root in each disk. By continuity the increasing
times converge to a hit of the bank. Every earlier point is off
the prefix and the future is disjoint from the disk, so this is
the first hit of the full chord.

It remains to identify the height at this hit. For each fixed
rational root, condition on the full chord and the incoming line
up to its first hit, together with their harmonic data
\cite[Theorems~1.7 and~1.8]{IV}. The prefix through $S$ and all
the maps $F_n$ are known. On the geometric event just described,
the stopped trace determines the contact chart and the tests.
We identify the height difference on this geometric event before
imposing the condition $D_{\rm obs}=0$.
In the contact chart used for $C_n$, the component adjacent
to the hit after the rest of the chord is removed is a subdomain
of $\HH$ which agrees with $\HH$ near zero. For all large $m$
and then all large $j$ the tests lie in that subdomain.
The conditional centered field there is a Dirichlet GFF.
Domain monotonicity of the Green function and nonnegativity of
the tests give the same variance bound as before. Thus the very
same averages read the boundary values for this conditioning.
The transition to a contact chart for the full configuration
fixes zero and extends conformally across it by reflection.
Its derivative at zero is positive, so the derivative correction
has the same limit from the two sides. The chain rule therefore
identifies $D_{\rm obs}$ with the physical height difference.

These identifications hold simultaneously for all rational roots
and all $n$ for which the geometric conditions hold. In particular,
on each sufficiently late $C_n$ the
height difference is zero. The line from $w_n$ subsequently follows
the chord by \cite[Theorem~1.7(ii)]{IV}.

Intersect over rational $0<s<S$. Given the interval, the chosen
point and any smaller open neighborhood in the statement, choose
$s$ in that interval with $\xi(s)$ inside the smaller neighborhood.
Take $S>s$ rational and a ball about $\xi(s)$ inside the
neighborhood meeting the chord only in the prescribed interval.
The shrinking approaches give a merger inside this ball before
exit, as required.
\end{proof}

\subsection{Agreement of flow lines away from a perturbation}
We use Lemma~\ref{dense} to identify a later arc by an interior
flow line whose entire approach avoids the perturbation.

\begin{lemma}[Agreement away from a perturbation]\label{code}
Fix a nonnegative $f\in C_c^\infty(D)$. Along a deterministic
sequence $a_n\downarrow0$ the chords $\xi_n^\pm$ of $H\pm a_n f$
converge almost surely to $\xi$ locally uniformly in capacity time.
On the same event, each compact subarc strictly inside a time
interval whose image misses $\supp f$ is traced exactly, in order,
by both $\xi_n^\pm$ for all sufficiently large $n$. The agreement
can be localized to arbitrarily small time margins around the subarc.
\end{lemma}

\begin{proof}
Fix rational times $0<l<b<c<r$ and a finite union $U$ of rational
disks with closure compact in $D\setminus\supp f$. Whenever
$\xi[l,r]\subset U$, Lemma~\ref{dense} supplies a rational root in
$U$ merging in $(l,b)$ and following the chord past $c$ before
exiting $U$. Parametrize the line from $w$ by exponentiated
whole-plane capacity of its evolving prefix in physical coordinates
up to exit. This clock is strictly increasing almost surely by
interior absolute continuity \cite[Remark~3.2]{IV}.

Enumerate triples $(w,u,v)$ with $w\in U\cap(\Q+i\Q)$ and positive
rationals $u<v$. Record the first triple for which the line stays
in $U$ through $v$, is injective on $[u,v]$ and traces there, in
order, a subarc of $\xi$ with endpoint times in $(l,b)$ and $(c,r)$,
respectively. The merger above supplies such a triple since the
chord is simple and both time windows are open. Use a cemetery
value if there is no such triple.

This label is measurable. For each integer $k\ge1$ consider the
compact set of pairs of times in $[u,v]$ separated by at least
$1/k$. Injectivity is equivalent to strict positivity of the
minimum distance between the two images on each nonempty such
set. The endpoint times on the simple chord, when they exist,
are unique and measurable by Borel inversion. Finally, we test
equality of the two oriented simple arcs by comparing their
parametrizations in the canonical clock of Section~\ref{sec:passages}.

For every countably valued measurable label $N$,
\[
 \PP\{N(H+af)\ne N(H)\}\longrightarrow0\qquad (a\to0).
\]
Indeed, the shifted laws converge in total variation by the
Cameron--Martin formula. Approximate $N$ on a compact set of large
measure by its continuous restriction there, using Lusin's theorem
in a metrizable distribution realization. Its image there is finite.
The same argument with a path-valued map gives convergence in
probability on finite time horizons. Diagonalize over signs, labels
and horizons with summable errors. On equality of a noncemetery
label the very same interior arc is used, since the fields coincide
on $U$ and the clock and stopped line there are local. Exhaust by
the rational choices. This proves the claim.
\end{proof}

We impose this simultaneously for a countable family of smooth bumps
supported in rational disks, equal to one on smaller concentric disks
and taking values in $[0,1]$. Input A applies to every shifted chord
in these sequences by Cameron--Martin equivalence. We also use
Input B for countably many test angles on each such chord.

\subsection{Proof of the local confinement estimate}\label{sec:passproof}
We return to the fields $h,H$ and the common neighborhood $V$
in Proposition~\ref{pass}.

\begin{proof}[Proof of Proposition~\ref{pass}]
Work on the event where the preceding conclusions hold for all
the fixed bumps, their chosen shifts and the test angles specified below.
Write $X,Y$ for coordinates of an orientation-preserving plane
homeomorphism straightening the arc to $(t,0)$, with $t$ its
chordal time. Work strictly inside the arc.
We will use the field agreement only on compact subsets of $W$.
Write $\mathcal R$ for the physical inverse image of a closed
coordinate rectangle. In particular its interior and exterior
are understood in the physical plane.

\lead{Step 1. The common prefix and the two cutoffs.}
Choose $0\le f\le1$
smooth, supported in a disk compactly inside $W$ meeting $\xi$
only in $I_1$, and equal to one on a smaller disk visited by
$\xi$. Such a choice from a fixed countable family of nested
rational disks is possible by simplicity and properness of the
ordinary chord. Choose $d_0<d$ and an open window $U$, all
strictly in $I_1$, so that
\[
 d_0<d<\inf U<\sup U<\min\{t:\xi(t)\in\supp f\}.
\]
Choose $L>c$ in $I_2$. Take $\mathcal R\Subset W$ around
$\xi[d,L]$ with room on all sides and disjoint from
$\xi[0,d_0]$. This uses positive distance between disjoint
compact subarcs. Choose $q>0$ so small that
\[
 [b-3q,L+3q]\subset I_2,\qquad \inf U>d+4q,\qquad
 \xi[d,L+3q]\subset\operatorname{int}\mathcal R .
\]
Write $M=L+3q$. Choose the second cutoff with
\begin{equation}\label{cut}
 0\le g\le1,\qquad g=1\ \text{near }\mathcal R,\qquad
 \supp g\Subset W\setminus\xi[0,d_0].
\end{equation}
We use one smooth cutoff for each nested pair of finite unions
of rational disks with the smaller closure inside the larger.
Compactness guarantees a suitable choice.

Here and below all field shifts appear in countable lists.
For each $f$ take the deterministic sequence of amplitudes
from Lemma~\ref{code}. For each $a$ in that sequence and
each $g$ take a deterministic sequence $\sigma_n\downarrow0$
along which the chords of
\begin{equation}\label{tilt}
                     H\pm(af+\sigma_n g)
\end{equation}
converge almost surely on compact capacity intervals to the
chords $\xi^\pm$ of $H\pm af$. Indeed the measurable chord
map is continuous in probability under the translations
$\pm\sigma g$ by the Cameron--Martin and Lusin argument of
Lemma~\ref{code}. Take a summable-error subsequence for
both signs and integer horizons. Equivalence under the fixed
shift $\pm af$ and absolute continuity of the completion
preserve the full-measure event. Input A applies to every
field in the lists, and we impose Input B at the central and
once-shifted fields for all rational $\beta\in(0,\pi)$ and
$\pi/2$. Thus no absolute continuity is needed for a shift
selected after observing the sample.

\lead{Step 2. One fixed disk for all accuracies.}
Fix $a$ in its sequence with $0<a/\chi<\pi/8$. Take it
sufficiently small that both $\xi^\pm$ trace
$\xi[b-2q,L+2q]$ exactly in order, with corresponding times
in $[d,M]$, and
\[
 \xi^\pm[d_0,M]\Subset W,\quad
 \xi^\pm[d,M]\subset\operatorname{int}\mathcal R,\quad
 \sup_{d\le t\le M}|X(\xi^\pm(t))-t|<q/4 .
\]
This is possible by the time localization and convergence in
Lemma~\ref{code}, since $\xi$ misses $\supp f$ throughout
$I_2$. The entry time to the common arc is smaller than
$b-q$ and the final time exceeds $L+q$, by evaluating the
last bound at these two endpoint times. In particular
\begin{equation}\label{thin}
 Y(\xi^\pm(t))=0\qquad(b-q\le t\le L+q).
\end{equation}
Also $\xi^\pm=\xi$ through $\sup U$. Indeed, by Input A the
central smooth prefix has clearance from $\supp f$ at small
radii. Up to that time both shifted smooth fields agree with
the central field along the prefix, so uniqueness gives the
same trace and the same capacity clock. Pass to the limit.

We detail a localization of Input B used twice below. If
$J$ is the first arc of a signed test $(J,P)$ and $O$ is
any open neighborhood of $J$ inside the matching disk, one
can retain a test piece compactly inside $O$ of degree one.
The test parameters meeting $J$ form a compact subset of the
interior of the parameter interval and of $P^{-1}(O)$.
Cover them by the interiors of finitely many closed intervals
inside $\operatorname{int}(I_P)\cap P^{-1}(O)$, merging overlapping or
touching intervals. The resulting endpoints miss $J$.
The restricted degrees add to one by excision. Each is
nonnegative since the smooth approximations have only
transverse zeros of sign $\operatorname{sgn}\sin\beta=+1$
and the parameter boundaries have positive clearance.
Thus one piece has degree one. All signs use arclength on
smooth arcs, which preserves the degree under the increasing
change of clock.

Take a central open subarc strictly in the smaller disk where
$f=1$. Its intersection with either $\xi^\pm[d,M]$ is
relatively closed with empty interior. To see the latter,
suppose there were a shared open arc. By simplicity it is
traced in the same or opposite order on the two chords.
Let $\alpha=a/\chi$ and test the higher field on a smaller
shared interval, localizing the test inside the plateau.
For like orientations take $0<\beta<\alpha$. Replacing the
higher arc by the identical lower arc preserves degree $+1$,
whereas all smooth crossings with the lower arc have sign
$\operatorname{sgn}\sin(\beta-\alpha)=-1$. For opposite
orientations take $\alpha<\beta<\pi$. Reversal gives degree
$-1$ and all smooth signs are positive. In either case the
test and the compact matching arcs are inside the region
of constant field difference with clearance, so Input A and
degree stability give a contradiction.

Choose $p=\xi(t_p)$ on this plateau arc outside both closed
sets. Fix an open disk $G$ about $p$ whose closure misses
$\xi^\pm[d,M]$ and lies in
\[
 \operatorname{int}\mathcal R\cap\{\sup U<X<b\}.
\]
This finishes the choice of $G$.

\lead{Step 3. The transverse test and the two limits.}
Test the central chord in $U$ with $\beta=\pi/2$. Write
$J=\xi|_{I_J}$ for the resulting arc and $P$ for the test on
$I_P$. By the localization above we may assume that $P$ lies
compactly in
\[
 \operatorname{int}\mathcal R\cap
 \{d<X<\min_{\overline G}X\}\setminus\supp f
\]
and in its matching disk. The smooth test $P^\eps$ has the
same containments for small radii and unit tangent $-iV$,
where $V=V^\eps$. Set
\[
 m_*=\min_{(s,t)\in\partial(I_J\times I_P)}
                    |\xi(s)-P(t)|>0 .
\]
Both $\xi^\pm$ agree with $\xi$ on $I_J$.

Given $\tau>0$, choose $\zeta>0$ so that for $b\le t\le c$
the points $(t,Y)$ with $|Y|\le\zeta$ lie in the rectangle
and within physical distance $\tau$ of $\xi(t)$. Choose
$\sigma=\sigma_n$ with $0<\sigma/\chi<\pi/8$ sufficiently
small and then $\eps$ sufficiently small. Denote the three
smooth chords of $H$ and \eqref{tilt} by $C_0,C_+,C_-$,
in capacity time. We require the following strict estimates.
\begin{enumerate}
\item[(i)] All three lie in a fixed compact subset of $W$ on
$[d_0,M]$, in $\operatorname{int}\mathcal R$ on $[d,M]$,
and satisfy $|X(C_i(t))-t|<q/2$ there. Moreover
$X(C_0(d))<\min_{P^\eps}X$, where the minimum is over the
test trace.
\item[(ii)] On $I_J$ each $C_i$ is within $m_*/3$ of $\xi$ uniformly,
and $P^\eps$ is within $m_*/3$ of $P$ in corresponding test
parameters. Hence every pair $(C_i|_{I_J},P^\eps)$ has
degree one by the straight-line homotopy on the parameter
boundary. In particular every chord hits the test in $I_J$.
\item[(iii)] $C_\pm[d,M]$ miss $\overline G$ and
$|Y(C_\pm(t))|<\zeta$ on $[b-q,L+q]$.
Also $C_0(t_p)\in G$ and $X(C_0(t))<L$ on $[d,t_p]$.
\end{enumerate}
These follow from compact clearance, \eqref{thin}, and uniform
continuity of the coordinate map on compact sets. First take
the limiting tilted chords close to $\xi^\pm$ on $[d_0,M]$,
then use Input A for these fixed fields, the central chord
and the test. The estimates hold for every sufficiently small
radius with this one $\sigma$.

\lead{Step 4. Ordering the three contacts.}
By \eqref{cut} and the choice of $f$, the central prefix through
$d_0$ has positive distance from both supports. For small
$\eps$ its smooth approximation stays more than $\eps$ away
from both supports. The same holds for their reflections across
$\partial D$, since both supports are compact in $D$. Thus the
boundary smoothing convention also gives identical velocities
along this initial segment. Uniqueness from the common
boundary root gives
\[
                  C_-(d_0)=C_0(d_0)=C_+(d_0)=x_0.
\]
From $d_0$ through $M$ the chords follow, up to increasing
reparametrization, the whole-plane fields
\[
 V_-=Ve^{-i\omega},\qquad V_0=V,\qquad V_+=Ve^{i\omega},
 \qquad \omega=\frac{a(f*\rho_\eps)+\sigma(g*\rho_\eps)}{\chi}.
\]
Here we extend the cutoffs by zero. Indeed the compact
containment in (i) puts each convolution disk in the field
agreement set for all small radii. The displayed fields are
defined on the entire plane, with $0\le\omega<\pi/4$ globally
and $\omega\ge\sigma/\chi$ on $\mathcal R$. This is why we
reserved the extra time interval from $d_0$ to $d$.

Let $\ell_i$ be the complete $V_i$-leaf through $x_0$.
The order comparison in Section~\ref{sec:orderleaves} applies to all three pairs
since $2\omega<\pi$. Inside $\mathcal R$ the three forward
pieces are disjoint, and the central piece is strictly right of
$\ell_+$ and strictly left of $\ell_-$. At every possible hit
of $\ell_i$ by $P^\eps$ we have, in arclength,
\[
       \det((P^\eps)',V_i)\ge\cos\omega>0 .
\]
Thus the test crosses each complete leaf from left to right,
at most once because that leaf separates the plane. This
applies even to contacts with portions outside the chosen
time intervals of the leaves. By (ii) each crossing exists
on the designated forward piece. At the central crossing the
test is already right of $\ell_+$ and still left of $\ell_-$.
The order along $P^\eps$ is therefore $+,0,-$.

\lead{Step 5. Enclosing the entire disk.}
Stop each chord at its first hit of $X=L$ after $d$. By (i)
these hits occur after $I_J$ and by $L+q$. Form a loop by
traversing the test from $+$ to $-$, the lower wall forward
to its stop, the connecting segment in $X=L$, and the upper
wall backwards to the test. The two walls are simple and
disjoint. Each meets the test only at its designated endpoint
and meets the terminal section only at its stop. The test is
simple and misses the terminal section. Thus this is a Jordan
curve, and its bounded component $D_\eps$ has closure in
$\operatorname{int}\mathcal R$ by applying the straightening
homeomorphism.

The point $C_0(d)$ is exterior. Indeed every point of the
loop has larger $X$, by (i) for the test and the gap
$\inf U>d+4q$ for the walls. Up to its stop the central chord cannot hit
a wall, and it stays strictly before $X=L$ through $t_p$.
Its unique crossing of the entrance lies between the two
contacts and occurs before $t_p$. Consequently $C_0(t_p)$
is inside. Since $\overline G$ is connected, contains this
point and misses all four sides, we have
$\overline G\subset D_\eps$.

The central chord crosses to the left of the oriented entrance.
The resulting orientation of the loop puts the interior on
the left of the forward lower wall and on the right of the
forward upper wall. We use no differentiability of the
straightening or of the terminal section.

\lead{Step 6. First exit for absolutely continuous paths.}
Take $\delta_0=\sigma/(2\chi)$. Write $E=-iV$ for the entrance
tangent field and $v=Ve^{iu}$ for any allowed velocity,
$|u|\le\delta_0$. The inward normal components on the three
smooth edges are
\[\begin{aligned}
 \det(E,v)&=\cos u,\\
 \det(V_-,v)&=\sin(\omega+u),\\
 -\det(V_+,v)&=\sin(\omega-u).
\end{aligned}\]
All are at least $\sin\delta_0>0$. For an open edge let $r$
be its local signed distance positive on the interior side.
At a putative first hit, continuity in position and compactness
of the allowed angle interval give
$\nabla r\cdot v\ge\frac12\sin\delta_0$ on a neighborhood of
the hit, uniformly in the angle. The neighborhood may depend
on $\eps$. Along a final time interval before contact this
inequality holds almost everywhere, so integration precludes
$r$ decreasing to zero.

At an entrance corner use the signed distances $r_E,r_i$ to
the two locally extended smooth edges, with the same signs as
above. They form smooth coordinates by transversality.
In these coordinates the incident arcs are the two positive
axes. Indeed the forward wall tangent has $dr_E(V_i)>0$,
and the entrance tangent pointing away from the corner has
$dr_+(E)>0$ at the upper end or $dr_-(-E)>0$ at the lower end.
The local interior is the positive quadrant, since it is on
the positive side along each open edge. Thus both coordinates
are positive just before a proposed first contact and both
satisfy the preceding derivative bound nearby. This excludes
a corner hit as well, without evaluating $u$ at a hitting time.

By Lemma~\ref{proper} the path must leave $D_\eps$ in finite
time. The only possible first exit is on $X=L$, including
its endpoints. Since $X<b$ on $G$, the path crosses each
section $X=t$, $b\le t\le c$, before this exit. The extreme
$Y$ values of the compact section of $\overline{D_\eps}$ are
on its boundary, hence on the walls. Every such wall visit
has capacity time in $[b-q,L+q]$ by (i) and the stopping rule,
so (iii) bounds both extremes in modulus by $\zeta$. All these
visits take place in $W$, proving the assertion.
\end{proof}

\section{Geometric confinement near the starting point}\label{sec:start}

The disk in Proposition~\ref{pass} depends on the field.
We now show that, at arbitrarily small scales, we can take a
disk centered at the prescribed starting point $z$. As before,
$B_r=B_r(z)$.

\begin{lemma}\label{start}
Almost surely for arbitrarily small $r>0$ there are $b>0$ and
$0<l<v$ with $\eta[0,v]\subset B_r$ such that the following
holds. For every $\tau>0$ all paths from $B_b$, with $\eps$
and $\norm u$ sufficiently small, approach every point of
$\eta[l,v]$ within $\tau$ before first exit from $B_r$.
\end{lemma}

It suffices to obtain such a passage with positive probability
at one deterministic point and one scale. Mixing under dyadic rescaling then gives
the result at arbitrarily small scales.

\subsection{Mixing under dyadic rescaling}
\begin{lemma}\label{mix}
For fixed $b\in\C$, rescaling about $b$ by $1/2$ is mixing for the
whole-plane field modulo $2\pi\chi\Z$. In particular a positive
probability event occurs at infinitely many dyadic zooms almost surely.
\end{lemma}
\begin{proof}
Translate $b$ to zero. It suffices to check mixing on characters
$\exp(i(h,f))$ with smooth compactly supported real $f$ satisfying
$\chi\int f\in\Z$. These generate the field modulo the period by
mean-zero tests and a single test of mass $1/\chi$. Their linear span
is dense in $L^2$ by the monotone class theorem.
Put $g_r(x)=r^{-2}g(x/r)$. The uniform phase kills the expectation
of the product unless $\int f+\int g=0$. If both masses vanish, the
cross covariance tends to zero by continuity of the logarithmic
potential of $f$ at zero. If the masses are opposite and nonzero,
\[
 \operatorname{Var}(h,f+g_r)=(\textstyle\int g)^2\log(1/r)+O(1)
\]
by the same continuity and a change of variables in the self-energy
of $g_r$. The expectation then tends to zero. This proves mixing,
and the last assertion follows from the ergodic theorem.
\end{proof}

\subsection{Confinement near a deterministic starting point}
\begin{proof}[Proof of Lemma~\ref{start}]
Fix an auxiliary deterministic root $z_0$. By Proposition~\ref{local},
a nontrivial arc of $\eta_{z_0}^0$ is an oriented subarc of a
boundary flow line $\xi$ whose field $H$ agrees with $h$ modulo
$2\pi\chi\Z$ on an open neighborhood $V$ of the arc. Choose two
open time intervals $I_1,I_2$ with disjoint closures strictly
inside this arc, in that order in the clock of $\xi$. Fix
$[t_1,t_2]\subset I_2$ with $t_1<t_2$ and an open neighborhood
$W\Subset V$ of $\xi[\inf I_1,\sup I_2]$. Proposition~\ref{pass}
gives a disk $G\Subset W$ centered on $\xi(I_1)$ from which all
sufficiently accurate trajectories approach the target arc
$\xi[t_1,t_2]$ before leaving $W$. The disk is the same for every
accuracy.

By Lemma~\ref{dense}, there is a rational point $w\in G$ whose
interior flow line of $H$ merges into $\xi$ in $I_1$ before
leaving $G$. It then follows $\xi$ through the target arc inside
$W$. Enclose the entire approach and the subsequent arc through
$\xi(t_2)$ in a finite union of rational disks compactly contained
in $W$. Lemma~\ref{locality} shows that the whole-plane flow line
from $w$ traces the same target arc in the same order.

Choose a subarc of the target with rational endpoint times $0<l<v$
in the clock of the whole-plane ray from $w$. Take a rational
$b>0$ with $\overline{B_b(w)}\subset G$ and an integer $N$ so
large that $B_N(w)$ contains $W$ and the ray through time $v$.
We have proved the desired passage property at some rational
root $w$ and integer scale $N$. The property now involves only
the original field and its rays. By countability, some deterministic
choice of $w,b,l,v,N$ has positive probability.

Here are measurability details, also used below. Work in a
standard Borel realization of the field with measurable
versions of the countably many rays. Use controls in
$L^1_{\rm loc}([0,\infty);\R)$ with its Polish topology.
The constraint $\norm u\le d$ is closed. The solution is Borel
in the field and parameters, by ordinary ODE approximation
or by approximating time controls in $L^1$ by step functions.
For fixed positive radius the solution depends continuously
on the control on finite time horizons by Gronwall and unit
speed. The smoothed field is jointly measurable in the field
and radius as a smooth function on compacts. For given target
time, a successful visit is a countable union over rational
times $s\ge0$ of the conditions that the distance be strictly
less than the tolerance and the entire prefix through $s$
stay strictly inside the large ball. Failure for some control,
starting point, radius and target time is therefore an analytic
projection of a Borel set for fixed tolerances and cutoffs.
It is measurable in the completed law. Use reciprocal integers
for tolerances and upper bounds on $\eps,\norm u$, and countable
unions and intersections for the remaining quantifiers.
This also justifies descending from the extension carrying
the chordal completions.

Translate and rescale the positive-probability event to the
fixed root and apply dyadic mixing Lemma~\ref{mix}.
Under a spatial dilation by $a>0$, the transformed control
is $u(as)$, preserving the bound. The ray is rescaled with
its clock and the radius of convolution is rescaled by the
same spatial factor. The event holds at arbitrarily small
scales as claimed.
\end{proof}

\section{Almost sure convergence of whole-plane flow lines}\label{sec:follow}

We prove Theorems~\ref{stable} and~\ref{main}. Lemma~\ref{start}
gives the first passage near $z$, and Proposition~\ref{pass}
allows us to continue along the ray. After matching the two
curves on finite segments, we rule out late returns to a bounded
set.

\subsection{Convergence on finite segments}
\begin{prop}\label{prefix}
The finite-prefix assertion of Theorem~\ref{stable} holds
simultaneously for every $T>0$.
\end{prop}
\begin{proof}
First consider $\norm{u_j}\to0$. Fix a tolerance $e>0$ and
choose a start from Lemma~\ref{start} with $r<e$ and $v<T$.
The latter follows by choosing $r$ smaller than the distance
from the root to some point visited before $T$. Cover $[l,T]$
by represented time intervals so short that the corresponding
compact pieces have physical neighborhoods of diameter less
than $e$ inside the agreement sets. Use a finite chain with
increasing right endpoints, the first overlapping $(l,v)$
and the last containing $T$ in its interior. For instance,
from a finite cover repeatedly choose the interval extending
furthest to the right at the preceding right endpoint.

Take disjoint increasing open time windows, the initial one
in $(l,v)$ and the first chart, one in each consecutive overlap,
and the last around $T$. These can be chosen just before
the successive right endpoints, shrinking the initial window
if needed. In each window choose a smaller open interval with
closure inside the window, the last still containing $T$.
Apply Proposition~\ref{pass} in each chart with its incoming
smaller interval and its outgoing window, targeting the closure
of the smaller outgoing interval. Use the increasing change
of clocks in each representation.

All entrance disks are now fixed. The initial visit from
Lemma~\ref{start} can be required to enter the first disk, since its center is a
point of $\eta[l,v]$.
At each subsequent stage require an approach closer than the
radius of the next disk to its center on the target, and at
the last stage approach $\eta(T)$ within $e$. There are only
finitely many error and radius thresholds to meet. The suffix
of an admissible path at a visit is admissible with the translated
time control. No uniqueness for a spatial feedback law is used.
The visit times can be taken strictly increasing by shrinking
the disks away from the next target within each simple chart,
and the first away from $z$.

Match successive pieces between the visits to the corresponding
pieces of $\eta$ by increasing homeomorphisms. Both initial
pieces stay in $B_r$, and each later pair lies in one physical
neighborhood of diameter less than $e$. This gives error at most
$2e$. A diagonal choice over $e\downarrow0$ gives the assertion.
It respects the time order even at self-contacts.

For errors vanishing only on compact sets take $R$ so large that
$\eta[0,T]$ is in $B_R$ with clearance. Replace each time control
by zero from first exit of $B_R$ onward. The resulting controls
converge uniformly to zero in essential supremum. Their matched
prefixes lie strictly inside $B_R$ for large $j$, so they are
also prefixes of the original paths.
\end{proof}

\subsection{Excluding late returns}\label{sec:infinity}
Convergence on every finite prefix still allows a return from
arbitrarily far away. We rule this out by applying the same
transverse test to the initial path and to any returning suffix.

\begin{lemma}\label{tail}
Almost surely, for every $m>0$ there are $R>m$ and $d>0$
such that every path starting in $B_m$ with
$\eps<d$, $\norm u<\pi/2$ and $e_{B_R}(\gamma)<d$ avoids $B_m$
after first exit from $B_R$.
\end{lemma}
\begin{proof}
By Proposition~\ref{interior} choose a compact subarc of $\eta$
and a degree-one test $P$ of relative angle $-\pi/2$ with
approximants $P^\eps$. Take $L$ beyond the subarc and $R$ so
large that the prefix through $L$ and the test have clearance
inside $B_R$. There exist $b,d>0$ such that for $\eps<d$
every path from $B_b$ with $\norm u<\pi/2$ and
$e_{B_R}(\gamma)<d$ hits $P^\eps$ before leaving $B_R$.
Indeed if this failed, take counterexamples with starts tending
to $z$ and both local errors and radii tending to zero. Truncate
the controls at first exit as above. Proposition~\ref{prefix}
gives matched prefixes inside $B_R$ and stability of degree
forces the intersections. This proves the claim.

A return to $B_b$ after that exit would force a second hit of
the very same test by applying the claim to the suffix. Both
hits are on a single complete transverse leaf, contradicting
Lemma~\ref{proper}. The global bound $\norm u<\pi/2$ is used
here even if travel between the hits goes far outside $B_R$.

Let $E_m$ be the event of the lemma at a fixed $m$.
It is measurable in the completed law by the argument in
Lemma~\ref{start}. Indeed constraints on $e_{B_R}$ can be
tested by integrals of $(|u|-d')_+$ on the times spent in
$B_R$ over finite horizons, with rational $d'<d$. First exit
of the open ball is measurable on continuous paths, and later
entry to $B_m$ can be detected at rational times. We can increase
$R$ to an integer and decrease $d$ to a reciprocal integer.
The events are decreasing in $m$, and their probabilities are
constant by translation and scale invariance, including the
control rescaling in Lemma~\ref{start}. Scaling multiplies the radius cutoff and preserves the angular
cutoff, so take their minimum in the rescaled assertion.
Since $\bigcup_n E_{1/n}$
has probability one, each $E_m$ has probability one. Intersect
over integer $m$.
\end{proof}

\subsection{Convergence of the entire ray}
\begin{proof}[Proof of Theorems~\ref{stable} and~\ref{main}]
Given a spherical tolerance choose $m$ so large that the
complement of $B_m$ has smaller spherical diameter. Take $R,d$
from Lemma~\ref{tail}. By transience choose $L$ with $\eta(L)$
strictly outside $\overline B_R$ and $\eta[L,\infty]$ outside
$B_m$. Match through $L$ by Proposition~\ref{prefix}. The
matched endpoint is beyond $B_R$ for large $j$. Both tails
then stay outside $B_m$ and can be matched arbitrarily.
This proves the sequential assertion of Theorem~\ref{stable}. Failure of \eqref{joint}
would give a contradicting sequence. Translation of the uniform
phase treats any fixed angle. Countable intersection gives
the stated simultaneous event. Taking $u=0$ gives both assertions
of Theorem~\ref{main}.
\end{proof}

\section{Stability of the flow-line map}\label{intrinsic}

We use Theorem~\ref{stable} to construct the version of the
flow-line map in Theorem~\ref{version}. The choice of version
matters when the perturbation can depend on the field.

\subsection{Construction of a continuous version}
An IG ray is initially defined up to a null set for each
deterministic starting point and angle. This matters even for
a perturbation in a single smooth direction. Choose a nonzero
smooth compactly supported mean-zero test $\varphi$ and
$f_0\in C_c^\infty(\C)$ with $\langle f_0,\varphi\rangle=1$.
The set of fields $g$ with $\langle g,\varphi\rangle\in\Q$
is null, since the pairing is a nondegenerate Gaussian. Yet
rounding $\langle h,\varphi\rangle$ to a multiple of $1/n$
selects $|a_n|\le 1/n$ for which $h+a_nf_0$ belongs to that
set. Arbitrary redefinition there can destroy continuity.

\begin{proof}[Proof of Theorem~\ref{version}]
We restore the angle $\theta$ and write $\eta=\eta_z^\theta(h)$.
We first work in the space of all continuous curves
$[0,1]\to\widehat{\C}$ modulo zero spherical Fr\'echet distance.
The quotient map from uniform path space is $1$-Lipschitz, so
the quotient is separable. It is also complete. From a Cauchy
sequence extract a subsequence with successive distances less
than $2^{-k}$. Reparametrize each successive representative to
be within $2^{-k}$ uniformly of its already chosen predecessor.
The resulting uniform limit represents a limit of the original
sequence in the quotient.

Let $T_n(g,y,\alpha)$ be the oriented smooth ray at radius
$2^{-n}$, $n\ge1$, with infinity appended. Lemma~\ref{proper}
applies to every such distribution after smoothing, since the
proof uses only the smooth real lift of the direction.
These maps are Borel by the ODE at finite times, using a fixed
compactification of the time interval and evaluation at rational
times. For each triple put
\[
 D_N=\sup_{j,k\ge N}\F(T_j,T_k),\qquad D=\inf_N D_N.
\]
If $D=0$, set $Q=\lim_n T_n$. Otherwise use $Q=T_N$ at the
first $N$ with $D_N<2D$. This preliminary choice is Borel.
If a tail lies in the closed ball of radius $e$ about a curve
$\eta$, then $Q$ is within $5e$ of $\eta$. Indeed $D\le2e$, and a selected
$T_N$ is within $2D$ of an arbitrarily late term.

A representative of $Q$ could visit infinity and return at an
exceptional triple. We choose a representative $q$ measurably
before stopping. Use the compactification of Section~\ref{introsetup}
for each $T_n$. If $D>0$, take the selected smooth ray in this
parametrization. If $D=0$, start with $N_0=0$ and recursively
take the least $N_k>N_{k-1}$ for which $D_{N_k}<2^{-k}$. Keep
the first chosen representative. At step $k$ align $T_{N_{k+1}}$
to the already aligned $T_{N_k}$ with uniform error less than
$2^{-k}$. Both indices belong to the tail defining $D_{N_k}$,
so we can use the first admissible map in a fixed countable dense
list of increasing piecewise linear homeomorphisms of $[0,1]$.
Uniform continuity of each curve ensures such a map exists.
All these choices are Borel, and the uniform limit $q$ of the
aligned curves represents $Q$.

In both cases $q(0)=y$ and $q(1)=\infty$. Set
$\tau=\min\{s\in[0,1]:q(s)=\infty\}\in(0,1]$ and let $\Phi$ be
the class of the proper path
\[
  t\longmapsto q\big(\tau t/(1+t)\big),\qquad 0\le t<\infty,
\]
with $\infty$ appended. The hitting time is Borel, as is the
map to the resulting compactified path $s\mapsto q(\tau s)$.
This path has zero distance from $s\mapsto q(s\wedge\tau)$.
Indeed any continuous nondecreasing surjection of $[0,1]$ onto
itself is a uniform limit of increasing homeomorphisms, obtained
by taking convex combinations with the identity.

Stopping is continuous at a proper reference ray $\eta$ in
the following sense. Fix $e>0$ and a reference prefix after
which the entire tail is within $e$ of infinity. Choose matching
error smaller than $e$ and smaller than the distance of this
prefix from infinity. A matched curve cannot reach infinity
during the prefix. After its first such hit its stopped value
is within $e$ of every remaining matched reference point.
Thus the stopped curve has distance at most $e$ from $\eta$,
for any chosen representative of the matched curve. In particular,
if $Q$ has distance zero from a proper ray, so does $\Phi$.
At every fixed deterministic pair Theorem~\ref{stable} gives
$Q=\eta$ almost surely in the quotient. This proves that $\Phi$
is a version of the IG ray.

For $g=h+f$ the smooth ray with angle $\alpha$ has error
\[
 u(s)=\alpha-\theta+
  \chi^{-1}(f*\rho_\eps)(\gamma(s)).
\]
By positivity and mass one, its absolute value is at most
$|\alpha-\theta|+\norm f/\chi$. Theorem~\ref{stable} places
a common tail in the $e$-ball about $\eta$ for all triples
in \eqref{cont} with $r$ sufficiently small. Apply the $5e$
bound to $Q$ and then the stopping observation to obtain
\eqref{cont}. For the local statement, on $B_R$ bound the convolution
by the essential supremum on $B_{R+1}$ for $\eps<1$.
If infinitely many preliminary curves $Q$ were farther than
$5e$ from $\eta$,
choose for each such index $j$ a term $T_{n_j}$ with $n_j\ge j$
farther than $e$. The sequential part of Theorem~\ref{stable}
rules this out. Again apply continuity of stopping at $\eta$.
\end{proof}

\subsection{Continuity on a full-measure domain}
For any given jointly measurable IG version $\Psi$, let
$\mathcal G_\Psi$ be the triples satisfying
\[
             \lim_{n\to\infty}\F(T_n,\Psi)=0,
             \qquad \F(\Phi,\Psi)=0 .
\]
These are Borel conditions for Borel $\Psi$. Every deterministic
pair has a full GFF section. On the same good base event the
convergence in
\eqref{cont} holds for $\Psi$ restricted to $\mathcal G_\Psi$.
In fact any subsequential limit of the smooth rays at a nearby
triple obeys the same small-distance bound, by \eqref{joint}.

\begin{cor}[Continuity on a full-measure domain]\label{domain}
For any jointly Borel IG version $\Psi$ there is a Borel
set $\mathcal D$ of triples, of full GFF measure at each fixed
pair of root and angle, such that $\Psi|_{\mathcal D}$ is
continuous at \emph{every} point of $\mathcal D$ under changes
of root, angle and uniformly small bounded field increments.
\end{cor}
\begin{proof}
Choose a Borel set $E$ of full field law at $(0,0)$ where
\eqref{joint} holds with limit $\Phi(g,0,0)$. Such a subset
exists by completion, or by the projection argument of
Lemma~\ref{start} applied to spherical distance.
Put
\[
 \mathcal D=\{(g,y,\alpha)\in\mathcal G_\Psi:
                     g(y+\cdot)+\chi\alpha\in E\}.
\]
Translation invariance and the uniform phase give full sections.
At every triple here, translating space by the \emph{fixed}
base root and absorbing the base angle into the phase transports
\eqref{joint} from $E$. Indeed the smooth trajectories translate
exactly, and translation extends to a uniformly continuous
homeomorphism of the sphere. Their dyadic limit at the base
triple is $\Psi(g,y,\alpha)$. The uniform estimate therefore
passes to the dyadic limits at all nearby triples in
$\mathcal D$, just as in Theorem~\ref{version}.
\end{proof}
This is a statement about the relative topology on the domain.
It makes no assertion that a typical field belongs to its
sections for all roots and angles simultaneously.

For coupled IG rays we can dispense with the domain in the
statement.

\begin{cor}\label{coupled}
Let $h$ have whole-plane GFF law $\mathsf P$ modulo $2\pi\chi\Z$.
Fix a deterministic pair $(z,\theta)$ and a jointly Borel IG
version $\Psi$ as in Corollary~\ref{domain}. Suppose that for
each $j$ there is a probability measure $\nu_j$ on $\C\times\R$
such that $\mathcal L(h_j,y_j,\alpha_j)\ll\mathsf P\otimes\nu_j$.
Assume that, almost surely, $h_j=h+f_j$ with $f_j\in L^\infty(\C;\R)$,
$\norm{f_j}\to0$, $y_j\to z$ and $\alpha_j\to\theta$. Then
\[
 \F\big(\Psi(h_j,y_j,\alpha_j),\Psi(h,z,\theta)\big)
 \longrightarrow0\quad\text{almost surely}.
\]
No independence between samples is required.
\end{cor}
\begin{proof}
Let $\mathcal D$ be the domain of Corollary~\ref{domain}.
The base triple belongs to $\mathcal D$ almost surely by the
full-section property at the fixed pair $(z,\theta)$. For each $j$,
Fubini and absolute continuity give the same assertion for
$(h_j,y_j,\alpha_j)$. Take a countable intersection and apply
Corollary~\ref{domain}.
\end{proof}
The conclusion also holds for a random limiting pair if
$(h,z,\theta)\in\mathcal D$ almost surely. This follows from
the same proof. Absolute continuity of the approximating laws
alone need not give this property at the limit. For example,
let $Z=\langle h,\varphi\rangle$ with $\varphi$ as at the start of
this section, and take $h_j=h$, $y_j=2^{-j}\lfloor 2^j Z\rfloor$
and $\alpha_j=\theta=0$. Give every possible pair $(y_j,0)$
positive mass under $\nu_j$. A product-null set then has a
$\mathsf P$-null section at each of these countably many pairs,
so the required absolute continuity holds. Yet the limit $z=Z$
lies on the graph
$y=\langle g,\varphi\rangle$. This graph has null field sections
at fixed $y$, and almost surely none of the approximating triples
belongs to it. Redefining the ray on the graph as either
$t\mapsto y+t$ or $t\mapsto y+it$ gives two Borel versions with
identical approximants but distinct values at the base. The
conclusion cannot hold for both versions.

With the limiting pair fixed, one can choose adaptively from countably many
deterministic smooth compactly supported shifts, roots and
angles, by Cameron--Martin equivalence. For completely arbitrary
choices \eqref{cont} uses the specified extension. It does not
prove that a fixed exceptional perturbed field has a unique
mollification limit.

\subsection{Homotopy in the complement of marked points}
On the good base event take any finite set $A\subset\C$
disjoint from the ray. For all sufficiently small perturbations
in \eqref{cont}, connect $z$ to $y$ by the short spherical
geodesic and follow the perturbed curve to infinity. Its
homotopy class relative to the endpoints in
$\widehat{\C}\setminus A$ is unchanged. The same holds for
all trajectories in \eqref{joint}. Indeed the compactified
reference ray has positive clearance from $A$. After matching
the two parametrizations, pointwise short geodesics give a
homotopy avoiding $A$. The initial endpoint moves along the
connector, so prepending the corresponding partial connector
fixes it throughout. The order of visits is controlled by the
increasing matchings used to construct the homotopy.

\par\medskip
\noindent\textit{Use of AI.}
We used OpenAI's ChatGPT to help develop and check arguments,
locate references, and draft and revise the manuscript.


\begin{thebibliography}{9}
\small\raggedright
\bibitem{BLR}
N.~Berestycki, B.~Laslier and G.~Ray.
\emph{Dimers and imaginary geometry}.
Ann. Probab. \textbf{48} (2020), 1--52. \arx{1603.09740}.

\bibitem{Dub}
J.~Dub\'edat.
\emph{SLE and the free field: Partition functions and couplings}.
J. Amer. Math. Soc. \textbf{22} (2009), 995--1054. \arx{0712.3018}.

\bibitem{FT}
Y.~Fan and Z.~Tu.
\emph{Constructing flow lines of the Gaussian free field via mollification}.
\href{https://hexagonmath.org/2612.08765v2}{\texttt{hexagon:2612.08765v2}},
December 26, 2026.

\bibitem{LR}
G.~F.~Lawler and M.~A.~Rezaei.
\emph{Minkowski content and natural parameterization for the
Schramm--Loewner evolution}.
Ann. Probab. \textbf{43} (2015), 1082--1120. \arx{1211.4146}.

\bibitem{I}
J.~Miller and S.~Sheffield.
\emph{Imaginary geometry I: Interacting SLEs}.
Probab. Theory Related Fields \textbf{164} (2016), 553--705.
\arx{1201.1496}.

\bibitem{IV}
J.~Miller and S.~Sheffield.
\emph{Imaginary geometry IV: Interior rays, whole-plane reversibility,
and space-filling trees}.
Probab. Theory Related Fields \textbf{169} (2017), 729--869.
\arx{1302.4738}. We use the numbering of the arXiv version.

\bibitem{SS}
O.~Schramm and S.~Sheffield.
\emph{A contour line of the continuum Gaussian free field}.
Probab. Theory Related Fields \textbf{157} (2013), 47--80.
\arx{1008.2447}.

\bibitem{SW}
O.~Schramm and D.~B.~Wilson.
\emph{SLE coordinate changes}.
New York J. Math. \textbf{11} (2005), 659--669. \arx{math/0505368}.

\bibitem{Zhan}
D.~Zhan.
\emph{Reversibility of chordal SLE}.
Ann. Probab. \textbf{36} (2008), 1472--1494. \arx{0808.3649}.
\end{thebibliography}
\end{document}